\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{float}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{aliascnt}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=blue!55!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\setlist{nosep,leftmargin=1.6em}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}

\crefname{theorem}{theorem}{theorems}
\crefname{lemma}{lemma}{lemmas}
\crefname{proposition}{proposition}{propositions}
\crefname{corollary}{corollary}{corollaries}

\newcommand{\R}{\mathbb R}
\newcommand{\X}{\mathcal X}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\B}{\mathcal B}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\RepoURL}{https://github.com/marc-harary/distance-to-instability}

\hypersetup{
  pdftitle={Computing Distance to Instability from Additive Summaries},
  pdfauthor={Marc Harary (mharary2@illinois.edu)},
  pdfsubject={A concise theory of attainable summaries, finite-support addition, and distance to instability},
  pdfkeywords={distance to instability, additive summaries, bounded replacement, Pearson correlation, robust statistics, differential privacy}
}

\title{Computing Distance to Instability from Additive Summaries}
\author{Marc Harary\\[-1pt]
\small Department of Computer Science, University of Illinois Urbana--Champaign\\[-1pt]
\small \href{mailto:mharary2@illinois.edu}{\texttt{mharary2@illinois.edu}}\\[-1pt]
\small Correspondence: \href{mailto:hararymarc2@gmail.com}{\texttt{hararymarc2@gmail.com}}}
\date{12 December 2026}

\begin{document}
\maketitle
\vspace{-.8em}

\begin{abstract}
A dataset is unstable for a statistical decision if replacing one record
can change the decision. For decisions based on fixed-dimensional sums of
record features, we compute the fewest replacements needed to reach an
unstable dataset. This distance to instability (DTI) applies, for example,
to tests of means, covariances, and regression coefficients. Each replacement
subtracts an observed feature vector and adds one from the public domain.
The attainable sums at each radius serve every decision on the same features.
The construction is exact for real-algebraic record features and semialgebraic
descriptions of the domain, feature map, and decision regions over an
explicitly represented real-algebraic field.

On a lattice, convolution computes removal sums in pseudopolynomial time.
Weak NP-completeness rules out a general strongly polynomial exact algorithm
unless $\mathrm P=\mathrm{NP}$. At a differentiable extremum, the added records
are critical points of one score restricted to their respective strata.
For degree-$\ell$ features on a $p$-dimensional box, an extremal batch uses
at most $(\ell+1)^p$ distinct values if each face has finitely many critical
points, all nonsingular. For Pearson correlation on a rectangle with positive
retained variances, two points suffice and can be necessary. At fixed radius
and feature family, the polynomially many subproblems can be solved in
parallel. DTI determines categorical smooth sensitivity and the maximum
probability of private release when every answer must agree with the observed
decision and abstention is allowed.

\end{abstract}


\smallskip
\noindent\textbf{Disclosure.}
The author conceived and directed the work, extending his earlier analysis of
local and $k$-ary sensitivity of Pearson correlation \citep{harary2024efficient}.
Generative-AI tools assisted with derivations, checking, software, experiments,
formalization, and editing.  The author selected the claims, reviewed the
arguments and artifacts, and assumes responsibility for the paper.

\section{Introduction}

How many replacements would make a significant correlation nonsignificant,
or reverse the sign of a fitted regression coefficient? Each question asks
how far the observed dataset lies from another with a different decision.
Let $f$ be a categorical decision. On the undirected graph joining datasets
that differ by one allowed edit, write $d$ for shortest-path distance. The distance from $D$ to a different label is

\begin{equation}
 \rho_f(D)=\min\{d(D,D'): f(D')\ne f(D)\}.
 \label{eq:opposite-radius}
\end{equation}
A dataset is locally unstable if a neighbor has a different label. When
$\rho_f(D)$ is finite, the penultimate dataset on a shortest path to an
opposite label is unstable. No closer dataset can be unstable, since one
more edit would then suffice to reach an opposite label. Thus the distance
to instability is $d_{\rm inst}(D)=\rho_f(D)-1$. Both distances are infinite
on a component with a single label.

Classical propose--test--release (PTR) uses this distance because, wherever
it is finite, one edit changes it by at most one. Even a useful lower bound
can be difficult to compute \citep{dworkroth2014}. Exact algorithms exist
for particular discrete problems. To our knowledge, this is the first exact
method that applies across the class of moment-based decisions studied here.

Each record $z$ contributes a feature vector $\psi(z)$. The statistic depends
only on the sample size and the sum of these vectors,

\begin{equation}
 M_\psi(D)=\sum_{z\in D}\psi(z),\qquad
 T(D)=\phi\bigl(|D|,M_\psi(D)\bigr),
 \label{eq:additive-summary}
\end{equation}
where $\psi:\X\to\R^{d_\psi}$ has dimension independent of the sample size.
The map $\phi$ may be nonlinear.  Means, variances, covariance matrices,
Pearson correlation, fixed-dimensional least squares, finite contingency
tables, and many moment tests have this form.

To find the summaries reachable in $q$ replacements, subtract the feature
sum of any $q$ observed records from $M_\psi(D)$ and add the feature sum
of any $q$ records in the public domain (\cref{thm:factorization,fig:decomposition}).
The first radius at which a reachable summary has a different label is
$\rho_f(D)$. A subset and a replacement batch that realize that summary
identify the edits. A new cutoff for the same statistic changes only which
summaries carry the opposite label (\cref{thm:profile-to-dti,cor:privacy}).

On a lattice, the removal sums form a multidimensional subset-sum problem.
Exact convolution is pseudopolynomial in the coordinate ranges and admits
parallel and sparse implementations.  The sparse running time depends on how many distinct pairs of subset size
and feature sum occur across all subsets (\cref{thm:lattice}).  Weak
NP-completeness rules out a general strongly polynomial exact algorithm
unless $\mathrm P=\mathrm{NP}$ (\cref{thm:hardness}).  When certification
suffices, sorting the observed coordinates gives outer boxes for all radii
through $K$ in $O(d_\psi n\log n+d_\psi K)$ work.  A box contained in the
observed decision region certifies stability.  A box extending outside it
may contain summaries that no edits attain.

For continuous additions the unknowns are the locations of the added
records.  At a differentiable extremum the locations are critical points of a
common score, each on its own stratum (\cref{thm:common-score}).  If the
features have degree at most $\ell$ on a $p$-box and the score is
face-regular, at most $(\ell+1)^p$ locations occur (\cref{cor:box-bound}).
Pearson correlation (PCC) is our worked example.  On a rectangle with positive retained variances, two distinct record
values suffice for either endpoint, and some endpoints require both (\cref{thm:pcc-two}).  For fixed
edit radius and feature family the number of candidates is polynomial in
the sample size.  Polylogarithmic parallel depth for the full computation
requires a fixed-dimensional endpoint solver with that depth in the stated
real-arithmetic model (\cref{thm:runtime}).

\paragraph{Formal verification.}
Lean~4 checks the moment identities for merging datasets, the nesting of
attainable sets, the PCC derivatives, and the nine-candidate localization
under its stated hypotheses. For the two-point bound, it checks the
mean-saddle argument, the localization step, and the boundary signs. The
assembly of that proof, the factorization, the general support and complexity
bounds, and the private-release theorem have paper proofs. The
\href{\RepoURL/blob/main/formalization/SHORT_PAPER.md}{verification table}
identifies the formal statements. The \href{\RepoURL}{repository} provides
the pinned build, theorem registry, longer monograph, and experiment code
and data.

\paragraph{Relation to prior work.}
Classical robust statistics studies influence, contamination, and breakdown
\citep{hampel1986robust,zuo2001breakdown}.
\citet{keavellamedina2026threshold} study how much contamination suffices
to cause a prescribed deviation and derive such thresholds for several
estimators and tests.  Deletion audits estimate how few
observations can overturn an empirical conclusion, including the sign of an
ordinary least-squares coefficient
\citep{broderick2023automatic,moitrarohatgi2023auditing}.
\citet{dick2023subset} use performance on large subsets of the observed
dataset to benchmark private estimators.  Our deletion profile retains the
worst attainable value for a given statistic, and a realizing deletion set
can be recovered from its construction.

In differential privacy, distance-based PTR uses separation from an unstable
set, and smooth sensitivity discounts local changes by their distance from
the observed dataset \citep{dworklei2009,nissim2007smooth,dworkroth2014}.
The score--test--release construction of \citet{shen2026efficientptr}
lower-bounds the distance to a region of excessive local sensitivity using
tractable, estimator-specific safety scores.  Here the target consists of summaries whose label differs from the observed
one. The first exact set that meets the target gives the reversal radius. An
outer set disjoint from the target certifies that more edits are needed.

Finite moment representations often allow arbitrary nonnegative weights
\citep{tchakaloff1957formules,winkler1988extreme}. Approximate optimal
design likewise assigns real masses to design points
\citep{kieferwolfowitz1960equivalence}. Each added record in a
finite dataset has weight one.  Even when the record locations vary
continuously, a location can occur only an integer number of times.  A
free-weight moment representation need not correspond to a batch of the
prescribed size.

\section{Attainable summaries under bounded replacement}

Let $D=(z_1,\ldots,z_n)$ be an indexed multiset in a public compact domain
$\X\subset\R^p$.  For two size-$n$ multisets, define the replacement distance
\begin{equation}
d_{\rm rep}(D,D')=n-\max\{|A|:A\text{ is a common submultiset of }D,D'\}.
 \label{eq:replacement-distance}
\end{equation}
Write $\A_K^{\rm rep}(D;T)$ for the values of $T$ on datasets at replacement
distance at most $K$ from $D$.  For each integer $q\ge0$, define the possible
removed and added feature sums by
\begin{align}
 \U_q(D)&=\left\{\sum_{i\in I}\psi(z_i):I\subseteq[n],\ |I|=q\right\},
 \label{eq:removal-set}\\
 \V_q(\X)&=\left\{\sum_{j=1}^q\psi(u_j):u_j\in\X\right\},
 \label{eq:addition-set}
\end{align}
with $\U_0=\V_0=\{0\}$.  For $q\le n$, one may pad a shorter edit by
replacing additional records with themselves.  The $q$-record layer thus
contains all states at distance at most $q$.

\begin{theorem}[Exact replacement factorization]
\label{thm:factorization}
For every statistic of the form \eqref{eq:additive-summary} and every integer
$K\ge0$, write $K_*=\min\{K,n\}$.  Then
\begin{equation}
 \A_K^{\rm rep}(D;T)
 =\bigcup_{q=0}^{K_*}
 \left\{\phi\bigl(n,M_\psi(D)-u+v\bigr):
 u\in\U_q(D),\ v\in\V_q(\X)\right\}.
 \label{eq:factorization}
\end{equation}
The identity also holds before applying $\phi$, giving the exact reachable
summary set.
\end{theorem}

\begin{proof}
Take $D'$ at replacement distance $q\le K$ from $D$.  Removing a largest
common submultiset from both datasets leaves $q$ original records and $q$
new ones.  Their respective feature sums $u$ and $v$ satisfy
$M_\psi(D')=M_\psi(D)-u+v$.  Conversely, choose a subset realizing
$u\in\U_q(D)$ and a batch realizing $v\in\V_q(\X)$.  Replacing the subset
with that batch takes at most $q$ edits and attains the stated summary.
No two size-$n$ datasets are more than $n$ replacements apart.
\end{proof}

\paragraph{Add/remove adjacency.}
For arbitrary finite multisets $D,D'$, define
\[
 d_\pm(D,D')=|D|+|D'|-2\max\{|A|:A\text{ is a common submultiset}\}.
\]
One edge inserts or deletes one record.  Write $\A_K^\pm(D;T)$ for the
values attainable within $K$ such edits.
\begin{corollary}[Add/remove factorization]
\label{thm:add-remove}
If $|D|=n$, then
\begin{equation}
 \A_K^\pm(D;T)=
 \bigcup_{a=0}^{\min\{K,n\}}\ \bigcup_{b=0}^{K-a}
 \left\{\phi\bigl(n-a+b,M_\psi(D)-u+v\bigr):
 u\in\U_a(D),\ v\in\V_b(\X)\right\}.
 \label{eq:add-remove}
\end{equation}
For fixed $(a,b,u)$, the addition problem has retained summary
$M_\psi(D)-u$, batch size $b$, and final size $n-a+b$.  The localization
result below applies when its differentiability hypotheses hold.
\end{corollary}

\begin{proof}
For a largest common submultiset $A$, write $D=A\uplus R$ and
$D'=A\uplus B$.  Then $|R|+|B|=d_\pm(D,D')$, and additivity gives the stated
summary.  Conversely, delete the $a$ records realizing $u$ and insert the
$b$ records realizing $v$.  This uses at most $K$ edits.
\end{proof}

A dataset at replacement distance $q$ lies on the slice $a=b=q$.  Its
add/remove distance is $2q$.  The edit metric therefore affects both DTI and
the associated privacy calibration.

\begin{proposition}[Scalar interval profiles]
\label{prop:intervals}
Fixing the indices allowed to change defines a replacement cell. Suppose
$\X$ is compact and path-connected and the scalar statistic $T$ is defined
and continuous on every such cell at radius $K$.  Then
$\A_K^{\rm rep}(D;T)$ is a compact interval.  Its endpoints are attained,
and the intervals are nested in $K$.  For a partial statistic continuous on
its defined cells, each compact connected defined cell has a compact interval
as its image.  Undefined states receive separate categorical values.
\end{proposition}

\begin{proof}
Fixing the edited indices gives a product of at most $K$ copies of $\X$,
hence a compact path-connected cell.  Every cell contains $D$ by
self-replacement, so their finite union is compact and path-connected.
Its continuous scalar image is a compact interval.  Increasing $K$ enlarges
the edit ball, so the images are nested.  On a compact connected defined
cell, continuity gives the same interval and attainment conclusions.
\end{proof}

For a total continuous scalar statistic under \cref{prop:intervals}, a
threshold decision changes within radius $K$ exactly when
$[T_K^\downarrow,T_K^\uparrow]$ contains a value with the opposite label.
At the threshold itself, use the label assigned by the decision rule.  For a partial
statistic, test the defined cells and the reachable undefined labels
separately.

\paragraph{Three records and a mean threshold.}
Take $D=(0,1,3)$, public domain $\X=[0,4]$, and the decision
$f(D)=\one\{\bar z\ge3\}$.  Here $\psi(z)=z$, $M_\psi(D)=4$, and
$\phi(n,m)=m/n$.  With one replacement,
\[
 \U_1(D)=\{0,1,3\},\qquad \V_1(\X)=[0,4],
\]
so the exact reachable sum set is
$\bigcup_{u\in\U_1}[4-u,8-u]=[1,8]$.  Every radius-one mean is therefore at
most $8/3$, and the observed label cannot change.  With two replacements,
$\U_2(D)=\{1,3,4\}$ and $\V_2(\X)=[0,8]$, giving the reachable sum interval
$[0,11]$.  Replacing $0$ by $4$ gives $(4,1,3)$, whose mean is $8/3$.
Replacing $1$ by $4$ then gives $(4,4,3)$, whose mean is $11/3$.  Thus
$\rho_f(D)=2$ and $d_{\rm inst}(D)=1$.  The first edit reaches a dataset
where one further edit reverses the label.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small,>=Latex,node distance=7mm and 15mm]
\tikzset{box/.style={draw=blue!55!black,rounded corners=2pt,fill=blue!3,
 minimum height=8mm,align=center,inner xsep=6pt},
 arr/.style={->,blue!60!black,line width=.9pt}}
\node[box] (m) {$M_\psi(D)$};
\node[box,right=of m] (r) {$M_\psi(D)-u$\\[-2pt]{\scriptsize $u\in\U_q(D)$}};
\node[box,right=of r] (a) {$M_\psi(D)-u+v$\\[-2pt]{\scriptsize $v\in\V_q(\X)$}};
\node[box,right=of a] (o) {$\phi(n,\cdot)$\\attainable output};
\draw[arr] (m)--node[above=2pt,font=\scriptsize] {remove $q$}(r);
\draw[arr] (r)--node[above=2pt,font=\scriptsize] {add $q$}(a);
\draw[arr] (a)--(o);
\node[orange!75!black,below=3mm of r,align=center,font=\scriptsize]
 {subset-sum reachability\\exact on a lattice};
\node[green!40!black,below=3mm of a,align=center,font=\scriptsize]
{common-score localization\\at regular endpoints};
\end{tikzpicture}
\caption{A replacement subtracts a sum of observed feature vectors and adds
a sum of the same number of feasible feature vectors.  Both depend on
$\psi$.  The final map $\phi$ determines which values are extremal.}
\label{fig:decomposition}
\end{figure}

A single reachable set can answer several questions. For example, crossing
a significance threshold and reaching a singular covariance matrix correspond
to intersections with two different regions of the same moment space.

A continuous objective attains both endpoints on a compact batch domain.
Without bounds on the added records, a single observation can make a mean or
variance arbitrarily large. Correlation illustrates a different difficulty.
Adding $(t,t)$ or $(t,-t)$ to noncollinear bivariate data drives the correlation
toward $1$ or $-1$, respectively, as $|t|\to\infty$. Neither value can occur
after finitely many additions because the original records remain noncollinear.
For attainment it also suffices that the reachable feature image be compact
and the objective continuous there.

\paragraph{Representative families.}
\Cref{tab:families} records the feature maps behind several familiar
statistics.  Here $\operatorname{vech}$ stores the upper triangle of a
symmetric matrix and $x$ includes an intercept when appropriate.  A fixed
monotone calibration of any displayed statistic can be absorbed into $\phi$,
so the corresponding test uses the same summary.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}
>{\raggedright\arraybackslash}p{.19\linewidth}
>{\raggedright\arraybackslash}p{.31\linewidth}
>{\raggedright\arraybackslash}p{.10\linewidth}
>{\raggedright\arraybackslash}p{.31\linewidth}@{}}
\toprule
Family & Per-record feature $\psi$ & Degree & Derived quantities\\
\midrule
Means and contrasts
& $z$
& $1$
& means, paired differences, fixed contrasts\\
Covariance and scatter
& $(z,\operatorname{vech}(zz^\top))$
& $2$
& variance, covariance, Hotelling-type moments\\
Pearson correlation
& $(x,y,x^2,y^2,xy)$
& $2$
& $r$, $t$ statistic, two-sided $p$-value\\
Fixed-dimensional OLS
& $(x,y,\operatorname{vech}(xx^\top),xy,y^2)$
& $2$
& coefficients, $R^2$, residual variance, $t/F$ decisions\\
Finite contingency table
& one-hot cell vector
& --
& proportions, odds ratios, chi-square decisions\\
Polynomial moments
& monomials through degree $\ell$
& $\ell$
& method-of-moments and polynomial boundaries\\
\bottomrule
\end{tabular}
\caption{Fixed-dimensional summaries and the statistics they determine.
Pearson correlation and least squares both use quadratic features,
although the resulting statistics are nonlinear functions of the sums.}
\label{tab:families}
\end{table}

On the nonsingular OLS branch, the table's feature sums determine
$\widehat\beta=(\sum xx^\top)^{-1}\sum xy$.  Singular Gram matrices form a
separate semialgebraic stratum and may themselves be designated unsafe.
For a partial statistic, one can compute reachability in the full summary
space before assigning labels to defined, singular, or boundary states.

\section{Finite localization of continuous additions}

All records in an added batch affect the same final summary.  Fix the
retained summary $m$ and the final sample size $n$.  For a batch
$B=(u_1,\ldots,u_q)\in\X^q$, the scalar objective is
\begin{equation}
 F_m(B)=\phi\left(n,m+\sum_{i=1}^q\psi(u_i)\right).
 \label{eq:batch-objective}
\end{equation}
Assume that $\X$ has a finite $C^1$ stratification, including its boundary
faces, and that $\psi$ is $C^1$ on each stratum.

\begin{theorem}[Common-score localization]
\label{thm:common-score}
Let $B^*=(u_1^*,\ldots,u_q^*)$ be a local extremum of
\eqref{eq:batch-objective}, with final summary
$m^*=m+\sum_i\psi(u_i^*)$.  Suppose $\phi(n,\cdot)$ is differentiable at
$m^*$ and put
\begin{equation}
 g^*=\nabla_m\phi(n,m^*),\qquad
 h_{g^*}(z)=\langle g^*,\psi(z)\rangle.
 \label{eq:common-score}
\end{equation}
If $u_i^*$ lies in the relative interior of a stratum $S_i$, then
\begin{equation}
 D(\psi|_{S_i})(u_i^*)^\top g^*=0.
 \label{eq:stationarity}
\end{equation}
Consequently, if the union of the stratumwise critical sets of $h_{g^*}$ has
$C$ points, the extremal batch is supported on at most $C$ points, with
integer multiplicities summing to $q$.
\end{theorem}

\begin{proof}
Vary only record $u_i$ along $S_i$.  The chain rule gives
\[
 \nabla_{S_i,u_i}F_m(B^*)
 =D(\psi|_{S_i})(u_i^*)^\top
   \nabla_m\phi(n,m^*),
\]
so first-order stationarity gives \eqref{eq:stationarity}.  The vector
$g^*$ is the same for every record.  If the union of the critical sets has
$C$ points, grouping equal record values gives at most $C$ support points
with integer multiplicities summing to $q$.
\end{proof}

The score depends on the final summary.  An endpoint calculation must
therefore solve the stationarity equations together with the requirement
that the gradient of $\phi(n,\cdot)$ at the resulting summary equals $g^*$.  At a polyhedral boundary, the
normal-cone inequalities also constrain feasible one-sided derivatives.
A zero gradient, a singular branch, or a positive-dimensional critical set
can leave infinitely many candidates.  Such a branch needs a separate support
argument or direct optimization over all $q$ records.

For polynomial features on a box, the face structure gives an explicit
count.  Call a score with $g\ne0$ \emph{face-regular} if on every relatively
open face it has finitely many tangential critical points, all nonsingular
in local coordinates.  Vertices count as zero-dimensional faces.

\begin{corollary}[Polynomial box bound]
\label{cor:box-bound}
Let $\X$ be a nondegenerate $p$-dimensional box and let each coordinate of
$\psi$ be a polynomial of degree at most $\ell\ge1$.  On every face-regular
score branch,
\begin{equation}
 C\le \sum_{s=0}^p\binom ps2^{p-s}(\ell-1)^s=(\ell+1)^p.
 \label{eq:box-bound}
\end{equation}
Thus an extremal $q$-batch has a representative supported on at most
$\min\{q,(\ell+1)^p\}$ record values.
\end{corollary}

\begin{proof}
On an $s$-dimensional face, tangential stationarity gives $s$ polynomial
equations of degree at most $\ell-1$.  The nonsingular critical points are
isolated zeros, so B\'ezout's bound gives at most $(\ell-1)^s$ on this face.
Each vertex contributes one candidate, with $0^0=1$ when $\ell=1$.  There are
$\binom ps2^{p-s}$ faces of dimension $s$.  Summing over $s$ gives
\eqref{eq:box-bound} by the binomial theorem.
\end{proof}

For quadratic features each face contributes at most one regular critical
point, so the bound is $3^p$.  Although candidate locations can vary
continuously, their masses in the empirical distribution of a nonempty batch
are $a_j/q$, where $a_j\in\mathbb N_0$ and $\sum_j a_j=q$.  An arbitrary
choice of weights need not have this form.

\Cref{fig:domain-atlas} illustrates how changing the public record domain
changes the strata on which the score must be critical.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \tikzset{domshape/.style={draw=gray!75,fill=gray!3,line width=.9pt},
           vertex/.style={rectangle,fill=blue!65!black,draw=blue!65!black,
                          minimum size=4.2pt,inner sep=0pt},
           boundary/.style={rectangle,rotate=45,fill=orange!82,draw=orange!60!black,
                            minimum size=4.5pt,inner sep=0pt},
           interior/.style={circle,fill=green!58!black,draw=green!45!black,
                            minimum size=4.7pt,inner sep=0pt}}

  \begin{scope}
    \node[font=\bfseries] at (1.55,3.20) {(a) Box};
    \draw[domshape] (.28,.74) rectangle (2.82,2.62);
    \foreach \x/\y in {.28/.74,2.82/.74,.28/2.62,2.82/2.62}
      \node[vertex] at (\x,\y) {};
    \node[boundary] at (1.84,.74) {};
    \node[boundary] at (.28,1.83) {};
    \node[interior] at (1.58,1.63) {};
  \end{scope}

  \begin{scope}[xshift=4.05cm]
    \node[font=\bfseries] at (1.55,3.20) {(b) Simplex};
    \draw[domshape] (.25,.74)--(2.88,.74)--(1.55,2.66)--cycle;
    \foreach \x/\y in {.25/.74,2.88/.74,1.55/2.66}
      \node[vertex] at (\x,\y) {};
    \node[boundary] at (.92,1.72) {};
    \node[boundary] at (2.20,1.72) {};
    \node[interior] at (1.56,1.43) {};
  \end{scope}

  \begin{scope}[xshift=8.10cm]
    \node[font=\bfseries,align=center] at (1.55,3.28)
      {(c) Smooth\\compact set};
    \draw[domshape] (1.55,1.67) ellipse (1.35 and .96);
    \node[boundary] at (.23264,1.45944) {};
    \node[interior] at (1.48,1.62) {};
    \draw[->,gray!70,line width=.7pt] (2.81859,1.99834)--(3.29037,2.23981);
    \node[boundary] at (2.81859,1.99834) {};
    \node[anchor=west,gray!75!black] at (3.20,2.40) {normal};
  \end{scope}

  \begin{scope}[xshift=12.15cm]
    \node[font=\bfseries,align=center] at (1.55,3.28)
      {(d) Category\\$\times$ interval};
    \foreach \x/\lab/\mid in {.48/{c_1}/1.37,1.55/{c_2}/1.88,2.62/{c_3}/1.18}{
      \draw[domshape,line width=1.2pt] (\x,.79)--(\x,2.53);
      \node[vertex] at (\x,.79) {};
      \node[vertex] at (\x,2.53) {};
      \node[boundary] at (\x,\mid) {};
      \node[below=3pt] at (\x,.79) {$\lab$};
    }
  \end{scope}

  \node[vertex] at (3.15,.18) {};
  \node[anchor=west] at (3.29,.18) {zero-dimensional stratum};
  \node[boundary] at (7.45,.18) {};
  \node[anchor=west] at (7.59,.18) {face-critical point};
  \node[interior] at (11.43,.18) {};
  \node[anchor=west] at (11.57,.18) {interior critical point};
\end{tikzpicture}
\caption{Candidate locations for a score with finitely many critical points
on each stratum.  A vertex is automatically critical on its own stratum.
On an edge, face, or interior, the score must be stationary along that
stratum.  The symbols mark possible locations.  Feasibility and the
one-sided derivative signs can rule out candidates at the boundary.}
\label{fig:domain-atlas}
\end{figure}

\paragraph{Exceptional branches.}
A statistic can admit a support bound even when the common score fails the
regularity test.  For correlation with nondegenerate retained data,
\cref{thm:pcc-two} obtains that bound from the geometry of the box.
A second route keeps all $q$ records as variables.  Suppose the public
domain, the feature graph, and the relevant graph of $\phi$ are compact semialgebraic
sets described over an explicitly represented real-algebraic field. Suppose
the retained data are represented over that field as well.  For fixed
$q$, quantifier elimination can test which output values are attainable,
and algebraic sample-point construction can produce a batch attaining an
endpoint \citep{basupollackroy2006}.  The same method tests reachability of
a separately specified semialgebraic undefined stratum and includes
disconnected, singular, and zero-gradient cases.  Its variable count grows
with $q$.

\section{Worked example: Pearson correlation}

How many replacements can make correlation undefined by making one
coordinate constant? Below that radius, each retained sample has positive
variance in both coordinates. We then ask where to place the added points
to maximize or minimize correlation. The general quadratic bound gives nine
candidate locations under face regularity. We show that at most two suffice.

For a bivariate dataset $D$, let
\begin{align*}
 Q_x(D)&=\sum_i(x_i-\bar x)^2,&
 Q_y(D)&=\sum_i(y_i-\bar y)^2,\\
 Q_{xy}(D)&=\sum_i(x_i-\bar x)(y_i-\bar y),&
 r(D)&=\frac{Q_{xy}(D)}{\sqrt{Q_x(D)Q_y(D)}}.
\end{align*}
The five raw moments $\sum x_i,\sum y_i,\sum x_i^2,\sum y_i^2,\sum x_i y_i$
determine these quantities. The public domain is the rectangle
$\X=[a_x,b_x]\times[a_y,b_y]$. A dataset is nondegenerate when both
coordinate scatters are positive. For the addition problem, fix a
nondegenerate retained dataset $A$ in $\X$.

Correlation becomes undefined as soon as either coordinate is constant. Let
$M_x(D)$ be the largest multiplicity of any $x$-coordinate in $D$, and define
$M_y(D)$ analogously. Set
\begin{equation}
 \nu(D)=\min\{n-M_x(D),\,n-M_y(D)\}.
 \label{eq:degeneracy}
\end{equation}

\begin{proposition}[Exact PCC degeneracy radius]
\label{prop:degeneracy}
The smallest replacement distance from a nondegenerate $D$ to a dataset with
zero variance in at least one coordinate is $\nu(D)$.  For every
$k<\nu(D)$, the attainable PCC set is a compact interval.  At and beyond
$\nu(D)$, the undefined label must be represented separately.
\end{proposition}

\begin{proof}
If every final $x$-coordinate equals $c$, at most $M_x(D)$ original records
can remain. Conversely, choose $c$ to be a most frequent $x$-coordinate and
replace the other $n-M_x(D)$ records by points with $x=c$. This gives the
exact distance to zero $x$-variance. Exchanging the coordinates gives the
distance to zero $y$-variance. Below their minimum, correlation is continuous
on every replacement cell. These finitely many products of rectangles all
contain $D$, so their union is compact and path-connected. Its image is a
compact interval.
\end{proof}

For a nonempty batch $U$, write $\mu(U)$ for its mean vector and $\Sigma(U)$
for its unnormalized centered scatter matrix. If $|A|=m$ and $|B|=q\ge1$, then
\begin{equation}
 \Sigma(A\uplus B)=\Sigma(A)+\Sigma(B)
 +\frac{mq}{m+q}\bigl(\mu(B)-\mu(A)\bigr)
                    \bigl(\mu(B)-\mu(A)\bigr)^\top.
 \label{eq:merge}
\end{equation}
Collapsing $B$ to $q$ copies of its mean removes the within-batch term
$\Sigma(B)$. The identity also shows that each coordinate scatter of the
combined sample is at least its value on $A$. Correlation is therefore
continuous on the compact set $\X^q$ and attains both endpoints.

\begin{theorem}[Two points suffice for a correlation endpoint]
\label{thm:pcc-two}
Let $A$ be a nondegenerate retained dataset in the rectangle $\X$. For any integer $q\ge1$, each endpoint of
\[
 \{r(A\uplus B):B\in\X^q\}
\]
is attained by a batch supported on at most two points of $\X$, with integer
multiplicities summing to $q$.  If the endpoint is $1$ or $-1$, repeating one point suffices. Some datasets require two distinct points.
\end{theorem}

\begin{proof}
At a maximum with correlation strictly between $-1$ and $1$, the first-order
conditions leave the sample mean as the only interior candidate. Perturbing
that record rules it out. The boundary signs then leave at most two locations.

\emph{Slice stationarity.}
Let $T=A\uplus B$ attain an endpoint and write
$X=Q_x(T)$, $Y=Q_y(T)$, $C=Q_{xy}(T)$,
$\xi_i=x_i-\bar x_T$, and $\eta_i=y_i-\bar y_T$.  Holding every added record
except $i$ fixed, the two slice derivatives have the signs of
\begin{equation}
 \eta_iX-C\xi_i,\qquad \xi_iY-C\eta_i.
 \label{eq:pcc-derivatives}
\end{equation}
At an interior record both derivatives vanish. For $|r(T)|<1$ we have
$C^2<XY$, so the two equations give $\xi_i=\eta_i=0$.

\emph{The mean is a saddle.}
Suppose an added record equals the total mean and lies in the interior. Move it
by $(s,t)=(a\sqrt X,b\sqrt Y)$ and put $c=(|T|-1)/|T|$. The new correlation is
exactly
\begin{equation}
 r_{a,b}=\frac{r(T)+cab}{\sqrt{(1+ca^2)(1+cb^2)}}.
 \label{eq:mean-saddle}
\end{equation}
At $(a,b)=(e,e)$ the change is $ce^2(1-r(T))/(1+ce^2)>0$.
At $(e,-e)$ it is $-ce^2(1+r(T))/(1+ce^2)<0$. Both moves are feasible
for sufficiently small $e>0$, ruling out an interior record.

\emph{Boundary signs.}
Put $u=(x-\bar x_T)/\sqrt X$, $v=(y-\bar y_T)/\sqrt Y$, and
$\rho=r(T)$. Write the standardized box as $[-a,b]\times[-c,d]$.
All four distances are positive because both coordinates vary in $A$.
The derivative signs are those of $D_x=v-\rho u$ and $D_y=u-\rho v$.
At a maximum the gradient is an outward normal. Thus $D_x\le0$ on the left,
$D_x\ge0$ on the right, $D_y\le0$ on the bottom, and $D_y\ge0$ on the top.
The tangential derivative vanishes in the relative interior of an edge.

Suppose $0<\rho<1$. The upper-left and lower-right corners violate the
horizontal sign condition. At a stationary bottom-edge point $u=-c/\rho$,
so relative-interior feasibility requires $c<\rho a$. At a stationary
left-edge point $v=-a/\rho$, feasibility requires $a<\rho c$. The two
inequalities together would give $ac<\rho^2ac$. The lower-left corner
requires the reverse weak inequalities $c\ge\rho a$ and $a\ge\rho c$.
Thus at most one of that corner and its two incident edge candidates can
occur. Negating both coordinates gives the same result at the upper-right
corner.

If $-1<\rho<0$, write $s=-\rho$. A stationary bottom-edge point would
have $D_y=c(1/s-s)>0$, violating the bottom sign. Interchanging the axes
or negating both coordinates rules out the other three edge interiors.
The upper-left corner would require both $d\le sa$ and $a\le sd$,
which is impossible since $s<1$. The lower-right corner fails in the same
way. If $\rho=0$, the tangential derivative is nonzero on every edge interior,
and only the lower-left and upper-right corners satisfy the signs.
Every added record thus belongs to the same set of at most two locations.
Reflecting the $y$-coordinate negates correlation and gives the result
for minima.

\emph{Perfect endpoints and sharpness.}
If $|r(T)|=1$, every record of $T$ lies on a line of nonzero slope. Repeating
any record of $A$ preserves that line and both positive variances.

For sharpness, take $\X=[-1,1]^2$, $q=2$, and
\[
 A=\{(-1,-1),(-1,0),(-\tfrac12,0),(0,1),(-\tfrac12,1)\}.
\]
Adding the two points
\[
 \left(-1,\frac{3-\sqrt{21}}{2}\right),\qquad
 \left(\frac{\sqrt{21}-5}{4},1\right)
\]
gives correlation $(4+\sqrt{21})/10$. To bound every one-point batch, put
$u=(10x+6)/7$ and $v=(5y-1)/7$. By \eqref{eq:merge}, two copies of $(x,y)$
give correlation $(11/14+uv)/\sqrt{(1+u^2)(1+v^2)}$. If $uv\le0$, this is
at most $11/14$. Otherwise one of $u,v$, say $w$, has $|w|\le4/7$ because
positive $v$ and negative $u$ both satisfy that bound. Cauchy--Schwarz gives
\[
 r^2\le\frac{(11/14)^2+w^2}{1+w^2}\le\frac{37}{52}
 <\left(\frac{4+\sqrt{21}}{10}\right)^2 .
\]
Thus every maximizing batch needs two points. An
\href{\RepoURL/blob/main/experiments/research/pcc-support/sharpness_certificate.py}{exact algebraic enumeration}
also identifies the displayed pair as the unique maximizer up to permutation.
\end{proof}

\Cref{fig:pcc-localization} shows the two boundary candidates for one
standardized box and one value of $\rho$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=1cm,font=\small]
  \draw[line width=.9pt] (0,0) rectangle (5.6,3);
  \draw[densely dashed,blue!65!black] (0,1.875)--(4.2,3);
  \draw[densely dotted,orange!80!black,line width=1pt] (0,.75)--(2.1,3);
  \filldraw[fill=orange!75,draw=black] (0,.75) circle (2.6pt)
    node[left=3pt] {left};
  \filldraw[fill=orange!75,draw=black] (4.2,3) circle (2.6pt)
    node[above=3pt] {top};
  \draw[red!70!black,line width=1pt] (1.32,2.17)--(1.48,2.33)
                                         (1.32,2.33)--(1.48,2.17);
  \node[anchor=north west,font=\scriptsize] at (1.48,2.18) {mean};
  \node[anchor=west,font=\scriptsize] at (2.55,.88)
    {dashed $D_x=0$};
  \node[anchor=west,font=\scriptsize] at (2.55,.52)
    {dotted $D_y=0$};
\end{tikzpicture}
\caption{Candidate locations for a PCC maximum with $\rho=1/2$ in a
standardized box $[-a,3a]\times[-3a,a]$. The lines $D_x=0$ and $D_y=0$
locate stationary points on horizontal and vertical edges, respectively.
Only the marked top and left points satisfy both tangency and the outward
normal signs. The common interior zero is the saddle in \eqref{eq:mean-saddle}.}
\label{fig:pcc-localization}
\end{figure}

\begin{corollary}[Exact PCC addition endpoints]
\label{cor:pcc-endpoints}
Fix the summary of a nondegenerate retained dataset and $q\ge1$. Suppose
the summary coordinates and box endpoints have effective real-algebraic
representations. For each $a=0,\ldots,q$, optimize over two points of $\X$
with multiplicities $a,q-a$. These $q+1$ problems include all one-point
batches. Each uses four location coordinates, independently of $q$.
Real quantifier elimination on the graph of the correlation, followed by
algebraic sample-point construction, returns both endpoints and realizing
batches. Restricting the two points to specified corners or edges can reduce the number
of unknown coordinates further.
\end{corollary}

For $1\le q<\nu(D)$, every choice of $n-q$ retained records has positive
variance in both coordinates. The corollary therefore solves the addition
problem for every retained summary at those radii. It remains to find the
summaries produced by actual removals.

\section{Exact removal reachability and complexity}

Suppose the observed feature vectors have nonnegative integer coordinates
after a known scaling and shift. Work in these coordinates and undo the shift
for each removal count $q$. Define the generating polynomial
\begin{equation}
 P(s,t_1,\ldots,t_{d_\psi})=
 \prod_{i=1}^n\left(1+s\prod_{h=1}^{d_\psi}
 t_h^{\psi_h(z_i)}\right).
 \label{eq:generating-function}
\end{equation}
The support of $[s^q]P$ is precisely $\U_q(D)$.

\begin{theorem}[Exact lattice reachability]
\label{thm:lattice}
For every $0\le q\le\min\{K,n\}$, the polynomial in
\eqref{eq:generating-function} gives $\U_q(D)$ exactly. Encode each pair of subset size and coordinate sum vector as an integer
without carries. Let $M$ exceed the largest index across all subset sizes. A balanced tree of exact dense convolutions has $O(\polylog(nM))$
parallel depth and $\operatorname{poly}(n,M)$ processors. For fixed
$d_\psi$ its work is pseudopolynomial in the coordinate ranges.
Alternatively, let $S=|\supp P|$ count the full support, with the removal
count attached to each sum. On a word RAM with words large enough for encoded
indices, Las Vegas Boolean convolution returns this entire support in
$O((n+S)\polylog(M(n+S)))$ expected time.
\end{theorem}

\begin{proof}
Selecting the second monomial of factor $i$ removes record $i$. The exponent
of $s$ counts the removals, and the remaining exponents give their feature
sum. Choose each radix larger than the maximum possible sum in its
coordinate. Including cardinality makes this encoding injective across
layers, and choosing $M$ larger than the largest code prevents wraparound.
In the balanced product tree, replacing every positive coefficient by one
after each exact integer convolution preserves support. Polylogarithmic-depth
dense convolution and comparison circuits give the depth bound. For the
sparse bound apply the $n$-fold Boolean convolution theorem of
\citet{bringmannnakos2021nfold} to the $n$ two-point input supports. The
layers through $K$ can then be read from the full output.
\end{proof}

Removal depends only on $\psi$, so a single computation serves all decisions
using those features. Write $N_q^{\rm rem}=|\U_q(D)|$ and $K_*=\min\{K,n\}$.
For each retained summary through radius $K_*$, suppose that if any added
batch gives a defined value, both extrema are attained. Assume each can be
attained with at most $C\ge1$ distinct record values, including at extrema
on exceptional strata. A batch of size $q$ distributes its records among
$C$ labeled locations, allowing zero multiplicities. The number of such
multiplicity vectors is
\begin{equation}
 N_C(q)=\binom{q+C-1}{C-1}.
 \label{eq:composition-count}
\end{equation}

\begin{theorem}[Runtime decomposition]
\label{thm:runtime}
For each retained summary and multiplicity vector, suppose an exact solver
finds both extrema across all strata or certifies that the statistic is
undefined throughout. Let $A$ and $L$ bound its work and depth, including
feasibility, definedness, and a constant number of comparisons. If removal has work
$W_{\rm rem}$ and depth $T_{\rm rem}$, all scalar endpoints through radius
$K$ can be computed with
\begin{align}
 W&\le W_{\rm rem}+A\sum_{q=0}^{K_*}N_q^{\rm rem}N_C(q),\label{eq:work}\\
 T&\le T_{\rm rem}+L+O\!\left(\log\!\left[1+
 \sum_{q=0}^{K_*}N_q^{\rm rem}N_C(q)\right]\right).\label{eq:depth}
\end{align}
For fixed $C$, the number of subproblems is at most
$n^{O(K)}(K+1)^{C-1}$. For fixed $K$ and $C$, polynomial solver work and
polylogarithmic solver depth give polynomial total work and polylogarithmic
depth in a parallel model with unit-cost exact real arithmetic and
comparisons. The exponent of $n$ in this enumeration depends on $K$.
\end{theorem}

\begin{proof}
For each of the $N_q^{\rm rem}$ retained summaries, the $N_C(q)$
multiplicity vectors define independent optimization problems. The support hypothesis covers both extremizers. Balanced reductions
at each $q$ followed by prefix minima and maxima produce the endpoints for
all radii with linear additional work and logarithmic depth in the number
of problems. Since $N_q^{\rm rem}\le\binom nq$, direct enumeration of the
removed subsets has polynomial work and polylogarithmic depth for fixed $K$.
Together these facts give the stated bounds.
\end{proof}

For the nondegenerate PCC subproblems of \cref{cor:pcc-endpoints}, $C=2$
gives $q+1$ multiplicity vectors. The number of distinct removal sums can grow exponentially when the edit
budget varies. Even deciding whether one
specified value is reachable is computationally hard.

\begin{theorem}[Weak NP-completeness]
\label{thm:hardness}
Given an integer bivariate dataset and $k$, deciding whether at most $k$
deletions leave a nondegenerate dataset with zero Pearson correlation is
weakly NP-complete, even when every $y$-coordinate is binary. Under full
replacement, deciding whether $\rho_f(D)\le k$ is weakly NP-complete even
for a sum-equality test on an explicitly listed finite integer domain.
\end{theorem}

\begin{proof}[Proof sketch]
The edited records and any replacement values give a polynomially checkable
witness. Both reductions start from \textsc{Subset Sum} with a prescribed
subset size $q$. For deletion, give the item records response $y=1$ and
place $q+1$ identical anchors in each response group. Zero covariance
requires equal group means. The anchor separation and a fractional offset
force the deleted items to be $q$ in number and to sum to the target.
Scaling clears the denominators.

For replacement, add a common offset to each item weight. Choose it so
that the required decrease in the total forces all $q$ replacements to be
zeros. The removed weights must then sum to the target. An edit-count
dynamic program over integer sums is pseudopolynomial in each construction.
\Cref{app:hardness} gives both reductions in full.

\end{proof}

A strongly polynomial exact algorithm for DTI on arbitrary lattice-valued
additive-summary tests would decide the second problem in polynomial time,
since $\rho_f=d_{\rm inst}+1$ whenever an opposite label is reachable.
Outer certificates can establish stability without solving this exact
reachability problem.

\section{Range-independent outer certificates}
\label{sec:outer}

\subsection{Projected-hypersimplex certificate}

At removal count $q\in\{0,\ldots,n\}$, replace each binary removal
indicator by a weight in $[0,1]$ while keeping their sum equal to $q$. Let
\[
 \Delta(n,q)=\{w\in[0,1]^n:\textstyle\sum_i w_i=q\}
\]
be the hypersimplex and define the projected retained-summary polytope
\begin{equation}
 \mathcal P_q(D)=
 \left\{M_\psi(D)-\sum_{i=1}^n w_i\psi(z_i):
 w\in\Delta(n,q)\right\}.
 \label{eq:projected-hypersimplex}
\end{equation}
The binary weights give the retained summaries of actual subsets. Allowing
fractional weights fills their convex hull, which can contain additional
summaries.

\begin{theorem}[Projected-hypersimplex certificate]
\label{thm:projected}
For every integer $q\in\{0,\ldots,n\}$,
\begin{equation}
 \mathcal P_q(D)=\operatorname{conv}\left\{
 M_\psi(D)-\sum_{i\in I}\psi(z_i):|I|=q\right\}.
 \label{eq:projected-hull}
\end{equation}
Every vertex can be obtained by removing the $q$ records with smallest
scores $\langle b,\psi(z_i)\rangle$ for an exposing direction
$b\in\R^{d_\psi}$. In fixed feature dimension, $O(n^{d_\psi})$
affine-separator patterns suffice to generate all vertices for this $q$,
counting records with identical feature vectors by multiplicity.

The set
\begin{equation}
 \mathcal C_q(D)=\mathcal P_q(D)+q\operatorname{conv}\psi(\X)
 =\operatorname{conv}\{M_\psi(D'):d_{\rm rep}(D,D')\le q\}
 \label{eq:smallest-convex}
\end{equation}
is the smallest convex set containing all summaries within $q$ replacements.
If $\phi(n,\cdot)$ extends continuously to $\mathcal C_q(D)$ and
$\psi(\X)$ is compact, the minimum and maximum of the extension on
$\mathcal C_q(D)$ enclose all attainable scalar values. If the observed features are effectively represented real-algebraic
numbers and the domain, feature graph, and graph of this extension have
fixed compact semialgebraic descriptions over such numbers, real quantifier
elimination computes both outer endpoints exactly. For a partial statistic, the decision test must also account for
its undefined states.
\end{theorem}

\begin{proof}
The hypersimplex is the convex hull of the binary vectors of weight $q$.
Affine projection gives \eqref{eq:projected-hull}. To expose one of its
vertices, maximize a linear functional in the interior of its normal cone.
This amounts to minimizing the sum of the $q$ removed scores. A generic
exposing direction gives different scores to distinct feature vectors. If
identical vectors tie at the cutoff, only the number removed affects the sum. The threshold signs of
$\langle b,\psi(z_i)\rangle-\tau$ form a central hyperplane arrangement in
$d_\psi+1$ parameters, with $O(n^{d_\psi})$ faces in fixed dimension
\citep{edelsbrunnerorourkeseidel1986}.

The summaries within distance $q$ are the sums of a retained summary and
$q$ inserted features, since self-replacement pads any shorter edit plan.
Taking convex hulls commutes with Minkowski addition, and the convex hull of
the insertion sums is $q\operatorname{conv}\psi(\X)$. This proves
\eqref{eq:smallest-convex}. The projected polytope has a finite facet
description in its affine hull. By Carath\'eodory's theorem, at most
$d_\psi+1$ points of $\psi(\X)$ suffice for a convex combination. These
descriptions and the graph of the extension give a real-algebraic formula
for the feasible objective values, whose extrema exist by compactness.
\end{proof}

An outer endpoint is attained by a dataset if some optimizer decomposes into
the summary of an actual retained subset and a sum of $q$ actual features
with integer multiplicities. An outer point alone need not give such a witness
(\cref{tab:guarantees}). To certify a label, the entire outer set must lie in a region that
guarantees that label, with any undefined outcomes treated according to the
decision rule.

These hulls also give a privacy score. Write $\mathcal R_k(D)$ for the exact
radius-$k$ summary set, and use $\mathcal C_{\min\{k,n\}}(D)$ at every radius
$k\ge0$. For adjacent $D,E$, the triangle inequality gives
$\mathcal R_k(D)\subseteq\mathcal R_{k+1}(E)$, and the same inclusion holds
after taking convex hulls. Fix for each label a public region containing
only that label on realizable states. Within a public integer radius cap $K\ge0$, let
$\bar\rho(D)$ be the first radius whose hull leaves the region for $f(D)$,
or $K+1$ if none does. Same-label neighbors use the same region, so the
shifted inclusion bounds the difference in $\bar\rho$ by one.
Opposite-label neighbors each witness failure by radius one when $K\ge1$.
Thus $\max\{0,\bar\rho(D)-1\}$ is a finite lower bound on DTI with sensitivity
at most one, as PTR requires.
Without a cap, take the first failing radius to be $\infty$ if none fails.

\subsection{Sorted moment boxes}

Coordinate bounds avoid optimization over the hull. Suppose the public
minimum and maximum of $\psi_j$ on $\X$ are $\ell_j$ and $u_j$. For
$0\le h\le n$, the smallest possible final sum in coordinate $j$ comes
from replacing the $h$ largest observed values by $\ell_j$. The largest sum
comes from replacing the $h$ smallest by $u_j$. Each coordinate interval is exact, but different coordinates can attain
their extrema on different datasets. Their product $B_h(D)$ can therefore
contain unattainable summaries. Set $B_h(D)=B_n(D)$ for $h>n$.

\begin{proposition}[Sorted moment boxes]
\label{prop:boxes}
For each integer $h\ge0$,
\[
 \mathcal R_h(D)\subseteq B_h(D),\qquad
 D\sim E\Longrightarrow B_h(D)\subseteq B_{h+1}(E).
\]
For each label, fix a sound test that certifies a box only if all realizable
states in it have that label. Require that certification of a box also
certifies every subbox, as for an inclusion-isotone interval extension.
For a public integer cap $K\ge0$, let $\rho_{\rm box}(D)$ be the first $h\le K$ at
which the test fails for $f(D)$, or $K+1$ if it never fails. Then
\[
 d_{\rm box}(D)=\max\{0,\rho_{\rm box}(D)-1\}
\]
has sensitivity at most one and satisfies $0\le d_{\rm box}(D)\le
d_{\rm inst}(D)$. Computing all boxes through $K\le n$ takes
$O(d_\psi n\log n+d_\psi K)$ work, plus the cost of the certification tests
to obtain the score.
\end{proposition}

\begin{proof}
The endpoints of each interval are the minimum and maximum of that
coordinate over $\mathcal R_h(D)$. Taking coordinate bounds of
$\mathcal R_h(D)\subseteq\mathcal R_{h+1}(E)$ gives the shifted box
inclusion. If a same-label neighbor certified the larger box, its test
would certify the smaller one. Failure at $h<K$ therefore forces failure
by $h+1$ across that edge. Failure at the cap can change the recorded
radius only to $K+1$ in the increasing direction. On an edge joining
distinct labels, soundness gives failure by radius one at both ends (and
$K=0$ gives score zero). This proves the sensitivity bound. If a reachable
state has another label, its box must fail, proving the bound by exact DTI.
Sorting each coordinate once and taking prefix sums gives the stated work.
\end{proof}

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}
                      >{\raggedright\arraybackslash}p{.67\linewidth}@{}}
\toprule
Computation & What it establishes\\
\midrule
Replacement factorization & All attainable summaries for the specified edit domain.\\
Lattice convolution & All removal sums, in pseudopolynomial time for fixed feature dimension.\\
Common-score equations & At a differentiable extremum, every added record is critical on its stratum. A finite critical set bounds the support.\\
Polynomial features on a box & At most $(\ell+1)^p$ support points for a face-regular score.\\
Pearson correlation & Two points suffice at each addition endpoint on a rectangle with positive retained marginal variances.\\
Outer hull or box & Containment in the observed label region certifies stability. A crossing can be unattainable.\\
Exact decision profile & The first opposite label gives the reversal radius. One fewer edit gives DTI when reversal is possible.\\
Distance-based PTR & Every released label agrees with the empirical call. The mechanism can abstain even at a stable dataset.\\
\bottomrule
\end{tabular}
\caption{What the summary computations establish about attainable values and decisions.}
\label{tab:guarantees}
\end{table}

\section{From attainable profiles to DTI and private release}

\subsection{From reachable summaries to decision radii}

On an undirected unweighted dataset graph with distance $d$, let $s(D)$
denote the state retained by a computation. Its radius-$k$ profile is
\begin{equation}
 \mathcal S_k(D)=\{s(D'):d(D,D')\le k\}.
 \label{eq:state-profile}
\end{equation}
Let $\B$ be a target set of states, such as those carrying a different
decision. Its first reachable radius is
\begin{equation}
 \rho_{\B}(D)=\min\{k:\mathcal S_k(D)\cap\B\ne\varnothing\},
 \label{eq:bad-radius}
\end{equation}
with value $\infty$ if the component never reaches $\B$.

\begin{theorem}[From reachable states to decision radii]
\label{thm:profile-to-dti}
The first radius at which the exact profile meets $\B$ is the distance from
$D$ to the nearest dataset with state in $\B$. Stored witnesses or predecessor
pointers can recover such a dataset. If an outer profile contains $\mathcal S_k(D)$ at
each $k\le K$ and avoids $\B$ through $K$, then $\rho_{\B}(D)>K$.

For a categorical decision $f=G\circ s$, set
$\B_f(D)=\{u:G(u)\ne f(D)\}$. Then $\rho_{\B_f}(D)=\rho_f(D)$, and the
distance to a locally unstable dataset satisfies
\begin{equation}
 d_{\rm inst}(D)=\max\{0,\rho_f(D)-1\}.
 \label{eq:dti-conversion}
\end{equation}
Both distances are infinite on a component with a single label.
\end{theorem}

\begin{proof}
The first two claims follow from \eqref{eq:state-profile} and set containment. If $\rho=\rho_f(D)<\infty$, a shortest path to a different
label has label $f(D)$ until its last edge. Its penultimate vertex is
unstable and lies at distance $\rho-1$. Conversely, an unstable dataset
at distance $j$ is incident to an unequal-label edge. At least one endpoint
of that edge differs from $f(D)$, giving $\rho\le j+1$. If no opposite
label is reachable, the entire component has one label and contains no
unstable vertex.
\end{proof}

Under the continuity and connectedness hypotheses of
\cref{prop:intervals}, the scalar values at radius $k$ fill the interval
$[T_k^\downarrow,T_k^\uparrow]$. The same pair of endpoints answers all
scalar threshold queries. A different label is reachable exactly when its
region meets the interval, with boundary points assigned by the threshold
rule.

\paragraph{Correlation significance.}
Consider the classical two-sided test of zero correlation with $n\ge3$ and
$0<\alpha<1$. Writing $t_{p,\nu}$ for the $p$-quantile of Student's $t$
distribution with $\nu$ degrees of freedom, we use the empirical rejection rule
\begin{equation}
 |r|\ge\tau_{n,\alpha}
 =\frac{t_{1-\alpha/2,n-2}}
 {\sqrt{t_{1-\alpha/2,n-2}^2+n-2}}.
 \label{eq:pcc-threshold}
\end{equation}
Exact classification requires a certified comparison with the cutoff
(\cref{app:biobank}). The nonrejection region is the open interval
$(-\tau_{n,\alpha},\tau_{n,\alpha})$. For nondegenerate $D$, search the
attainable correlation intervals at radii $k<\nu(D)$ for an opposite label.
In \cref{fig:first-hit}, the interval first reaches the nonrejection region
at radius two. If the label stays the same at every $k<\nu(D)$, then the
first change occurs at $\rho_f(D)=\nu(D)$, when the undefined label becomes
reachable.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.2cm,font=\small,>=Latex]
\def\tc{.48}
\fill[blue!6] (-.2,\tc) rectangle (4.4,1);
\fill[gray!10] (-.2,-\tc) rectangle (4.4,\tc);
\fill[blue!6] (-.2,-1) rectangle (4.4,-\tc);
\draw[->] (-.25,-1.05)--(-.25,1.08) node[above left] {$r$};
\draw[->] (-.27,-1.05)--(4.7,-1.05) node[right] {$k$};
\draw[dashed,blue!55!black] (-.25,\tc)--(4.4,\tc);
\draw[dashed,blue!55!black] (-.25,-\tc)--(4.4,-\tc);
\node[left] at (-.25,\tc) {$\tau$};
\node[left] at (-.25,-\tc) {$-\tau$};
\foreach \x/\lo/\hi/\col in {0/.69/.69/blue,1/.57/.82/blue,2/.24/.90/orange,3/-.06/.95/gray,4/-.63/.98/gray}{
 \draw[\col!70!black,line width=1.6pt] (\x,\lo)--(\x,\hi);
 \draw[\col!70!black] (\x-.08,\lo)--(\x+.08,\lo);
 \draw[\col!70!black] (\x-.08,\hi)--(\x+.08,\hi);
 \node[below] at (\x,-1.05) {$\x$};}
\draw[orange!80!black,densely dotted] (2,-1.03)--(2,1.02);
\node[orange!80!black,anchor=west,font=\scriptsize] at (2.08,-.78)
 {$\rho_f(D)=2$};
\end{tikzpicture}
\caption{Schematic attainable correlation intervals at integer edit radii.
The observed value lies above $\tau$. At $k=2$ the interval first enters
$(-\tau,\tau)$, giving $\rho_f(D)=2$ and $d_{\rm inst}(D)=1$.}
\label{fig:first-hit}
\end{figure}

\subsection{Privacy consequences}

\begin{corollary}[PTR and categorical smooth sensitivity]
\label{cor:privacy}
On an undirected unweighted dataset graph, $d_{\rm inst}$ changes by at most
one along each edge of a nonconstant component. It is infinite throughout
each constant component. Any public cap $K\ge0$ gives a globally
$1$-Lipschitz score $\min\{d_{\rm inst},K\}$ for the noisy test in PTR.
With discrete loss, let $LS_f^{(k)}(D)$ denote the largest local sensitivity
at a vertex within distance $k$ of $D$, and let $SS_{\beta,f}$ denote
$\beta$-smooth sensitivity. On a nonconstant component, for $\beta\ge0$,
\begin{equation}
 LS_f^{(k)}(D)=\one\{k\ge \rho_f(D)-1\},\qquad
 SS_{\beta,f}(D)=e^{-\beta d_{\rm inst}(D)}.
 \label{eq:categorical-ss}
\end{equation}
Both sensitivities are zero on a constant component.
\end{corollary}

\begin{proof}
Distance to a fixed nonempty set in a component changes by at most one across an edge.
Truncation retains this bound and assigns a constant score on components
without an unstable vertex. The noisy-distance PTR test uses this score
\citep{dworklei2009}. The local sensitivity of $f$ at a vertex equals one
exactly when an adjacent label differs. Thus $LS_f^{(k)}(D)=1$ exactly
when the ball contains an unstable vertex. Maximizing
$e^{-\beta k}LS_f^{(k)}(D)$ over $k\ge0$ gives \eqref{eq:categorical-ss}
\citep{nissim2007smooth}.
\end{proof}

A mechanism is \emph{selectively correct} if at every $D$ it returns
either $f(D)$ or an abstention symbol $\bot$ outside the range of $f$.
The recurrence below occurs in private binomial testing and partition
selection \citep{awanslavkovic2018ump,desfontaines2022partition}.
For saturated PTR, \citet[Proposition~1]{gucai2026saturated} show that it
gives the largest nondecreasing release probabilities allowed between adjacent
stability layers. On a dataset graph, a shortest path gives the same upper
bound for every selectively correct mechanism, even when two datasets at the
same radius have different release probabilities.

\begin{theorem}[Pointwise-optimal selectively correct release]
\label{thm:selective-frontier}
Let $f$ be a categorical decision on an undirected unweighted dataset graph.
For $\eps\ge0$, $0\le\delta<1$, and integers $t\ge1$, define
\begin{equation}
 \lambda_1=\delta,\qquad
 \lambda_{t+1}=\min\{1,\ e^\eps\lambda_t+\delta,\
 1-e^{-\eps}(1-\lambda_t-\delta)\},\qquad \lambda_\infty=1.
 \label{eq:release-recurrence}
\end{equation}
The radial mechanism that releases $f(D)$ with probability
$\lambda_{\rho_f(D)}$ and otherwise outputs $\bot$ is
$(\eps,\delta)$-differentially private and selectively correct.  Every other
selectively correct $(\eps,\delta)$-private mechanism releases at $D$ with
probability at most $\lambda_{\rho_f(D)}$.
\end{theorem}

In \cref{fig:release-frontier}, using only the release-event inequality
would overstate the permitted probability at radius five.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.78cm,y=4.0cm,font=\small,>=Latex]
  \draw[->] (.75,0)--(10.35,0) node[right] {$\rho_f(D)$};
  \draw[->] (1,-.02)--(1,1.08) node[above] {release probability};
  \foreach \x in {1,2,3,4,5,6,7,8,9,10}
    \draw (\x,.012)--(\x,-.012) node[below=2pt,font=\scriptsize] {$\x$};
  \foreach \y/\lab in {0/0,.5/{.5},1/1}
    \draw (1.04,\y)--(.96,\y) node[left=2pt,font=\scriptsize] {$\lab$};
  \draw[gray!65,densely dashed,line width=1pt]
    (1,.05)--(2,.132)--(3,.268)--(4,.492)--(5,.862)--(6,1)--(10,1);
  \draw[blue!65!black,line width=1.6pt]
    (1,.05)--(2,.132)--(3,.268)--(4,.492)--(5,.722)--(6,.862)--
    (7,.947)--(8,.998)--(9,1)--(10,1);
  \foreach \x/\y in {1/.05,2/.132,3/.268,4/.492,5/.722,6/.862,7/.947,8/.998,9/1,10/1}
    \fill[blue!65!black] (\x,\y) circle (1.7pt);
  \draw[orange!80!black,thin,->] (5.85,.61)--(5.07,.707);
  \node[orange!80!black,anchor=west,font=\scriptsize]
    at (5.82,.60) {abstention bound};
  \draw[blue!65!black,line width=1.6pt] (6.45,.48)--(7.10,.48);
  \node[anchor=west,font=\scriptsize] at (7.18,.48) {optimal $\lambda_\rho$};
  \draw[gray!65,densely dashed,line width=1pt] (6.45,.38)--(7.10,.38);
  \node[anchor=west,font=\scriptsize] at (7.18,.38) {group-privacy envelope};
\end{tikzpicture}
\caption{Optimal release probabilities (solid) and the capped group-privacy
upper bound (dashed) at $(\eps,\delta)=(0.5,0.05)$. The curves agree
through radius four. The abstention constraint lowers the attainable
probability at radii five through eight, and release is certain from radius
nine onward. Lines join the integer radii for readability.}
\label{fig:release-frontier}
\end{figure}

\begin{proof}
For $0\le\lambda_t\le1$, both affine entries in
\eqref{eq:release-recurrence} are at least $\lambda_t$. Thus the sequence
lies in $[0,1]$ and is nondecreasing. On a nonconstant component,
same-label neighbors have distances to the same opposite-label set, so their
radii differ by at most one. For consecutive probabilities
$\lambda_t\le\lambda_{t+1}$, the two potentially binding inequalities are
\[
 \lambda_{t+1}\le e^\eps\lambda_t+\delta,\qquad
 1-\lambda_t\le e^\eps(1-\lambda_{t+1})+\delta.
\]
The first inequality applies privacy to release, the second to abstention
in the reverse direction. These give the affine terms of \eqref{eq:release-recurrence}. On an
edge joining different labels, each endpoint has radius one. Both output
laws put mass $1-\delta$ on $\bot$ and mass $\delta$ on their respective
labels, so every event probability differs by at most $\delta$.

For optimality, take a shortest path from $D$ to an opposite label. All
vertices before the last have label $f(D)$. At the last vertex selective
correctness assigns zero probability to $f(D)$, so privacy bounds release
at its predecessor by $\delta$. Now walk backward along the path. If release has probability $p$ at one
vertex, privacy bounds it at the next by the right-hand side of
\eqref{eq:release-recurrence} with $\lambda_t=p$. Both affine terms increase
with $p$, so induction bounds release at $D$ by
$\lambda_{\rho_f(D)}$. On a component with one label, deterministic
release is private and attains $\lambda_\infty=1$.
\end{proof}

\section{Decision stability in observed and simulated data}

\subsection{An exact replacement radius for a UK Biobank association}
\label{sec:gwas-audit}

In UK Biobank, it takes \textbf{1,272} participant replacements to make the
association between \texttt{rs7903146} allele dosage and type 2 diabetes
nonsignificant in the unadjusted two-sided Pearson test. Table~2 of
\citet{lehrer2021tcf} reports three genotype counts for each of two groups,
27,759 participants with type 2 diabetes and 451,276 with no diabetes.
These six cells give $p=3.16\times10^{-179}$ at the observed table,
below the conventional common-variant genome-wide cutoff
$5\times10^{-8}$ \citep{jannot2015threshold}.

Each replacement may change both genotype and diagnosis. Up to the first
reversal, the largest $p$-value at each radius comes from changing TT to CC
among participants with type 2 diabetes. After 1,271 such replacements it
is $4.72\times10^{-8}$. The 1,272nd raises it to $5.23\times10^{-8}$.
Thus $\rho_f=1{,}272$ and $d_{\rm inst}=1{,}271$.
\Cref{app:biobank} proves optimality over the six cells and certifies both
cutoff comparisons.

For this association, a much smaller stability certificate suffices for
private release. At
$(\eps,\delta)=(2,10^{-6})$, Laplace PTR releases the call with
probability $97.19\%$ at a stability score of eight and $99.62\%$ at nine.
The sorted moment boxes of \cref{prop:boxes} certified stability through
the benchmark cap of 128 replacements, giving release probability above
$99.99\%$. At $\eps=2$, adding independent Laplace noise of scale $2/\eps$
to each cell count preserved the hit in all 20,000 trials. Local randomized
response on each participant's dosage and diagnosis, with $\eps/2$ for each,
preserved it in 3 of 20,000 trials at $\eps=2$ and 19,959 of 20,000 at
$\eps=4$. Each budget covers one fixed marker. Releasing an entire scan
requires joint privacy accounting.

A smaller cohort shows why the edit model matters. In the PLINK tutorial,
\texttt{rs2222162} was the sole significant marker in 68,727 defined tests
of a simulated trait in 89 HapMap participants
\citep{purcell2007plink,plinktutorial2026}. \Cref{fig:gwasmanhattan} shows the scan.
At the panel's Bonferroni cutoff, the hit survived every deletion of up to
three participants. Replacing one participant reversed it, so Laplace PTR
releases this hit with probability $\delta$. \Cref{app:hapmap} gives the
edit witnesses and the comparison at $5\times10^{-8}$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/gwas_manhattan.pdf}
\caption{Two-sided Pearson tests of the simulated HapMap tutorial trait.
Each of the 68,727 points is a marker with a defined test, ordered by
chromosome. The dashed line is the panel's Bonferroni cutoff on the
$-\log_{10}p$ scale. The star marks the sole hit, \texttt{rs2222162}.
The diamond marks \texttt{rs219746}, the nonsignificant marker with the
smallest $p$-value.
\href{\RepoURL/blob/main/experiments/gwas_hapmap.py}{Scan and plotting code}.}
\label{fig:gwasmanhattan}
\end{figure}

\subsection{Private decisions near the cutoff in large cohorts}
\label{sec:ptr-baselines}

We simulated 12,000 cohorts, with 500 for each combination of two tests,
four sample sizes ($100$, $1{,}000$, $10{,}000$, $100{,}000$), and three
signal settings (null, fixed effect, near the cutoff). The two-sided
variance test used a chi-square reference at $\alpha=0.05$ on clipped
observations. The single-marker test used binomial dosages at allele
frequency 0.30, a clipped quantitative trait, and $\alpha=5\times10^{-8}$.
For the near-cutoff settings we matched post-clipping variance or
pre-clipping correlation to the upper critical value at each sample size.

We compared four mechanisms at a common privacy budget against each cohort's
unperturbed call. PTR used the sorted-box score capped at 128. Noisy moments
added Laplace noise to the two variance sums or five correlation sums,
calibrated to their joint $\ell_1$ sensitivity, then recomputed the test.
The other two mechanisms used randomized response on the call or Laplace
noise on the $p$-value. All three alternatives always answered.

\begin{figure}[htbp]
\centering
\includegraphics[width=.90\linewidth]{figures/cohort_boundary_f1.pdf}
\caption{Discovery $F_1$ for recovering significant calls in the unperturbed
near-cutoff samples at $(\eps,\delta)=(2,10^{-6})$. Each point pools 500 independent cohorts. Abstention on a significant test
counts as a missed discovery. Noisy-moment counts are estimated from 256
noise draws per cohort.
\href{\RepoURL/blob/main/experiments/cohort_scale.py}{Code} and
\href{\RepoURL/tree/main/experiments/results/cohort-scale}{counts and design}.}
\label{fig:cohortscale}
\end{figure}

At $n=100{,}000$ and $(\eps,\delta)=(2,10^{-6})$, PTR answered $89.2\%$
of near-cutoff variance tests and $67.4\%$ of near-cutoff marker tests in
expectation. Noisy moments achieved higher discovery $F_1$ for both tests, with scores of
$0.994$ versus $0.924$ for variance, and $0.974$ versus $0.786$ for the
marker (\cref{fig:cohortscale}). Of the 500 marker tests, 242 were originally
significant. For noisy moments we estimated about five false positives and
seven false negatives. Every PTR answer agreed with the original call, but
PTR withheld about 85 significant and 78 nonsignificant calls in expectation.
With a fixed marker effect at the same sample size, all 500 original calls
were significant and both methods attained $F_1=1.000$ to three decimals.
\Cref{app:other-cohorts} reports coverage in the hospital, examination, and
maize data.

\subsection{A ceiling on selectively correct release in small samples}
\label{sec:ptr-small-sample}

One or two bounded replacements could reverse $89.3\%$ of 24,000 variance
decisions at $n\in\{10,14,18\}$ and $\alpha=0.05$.
At $(\eps,\delta)=(2,10^{-4})$, Laplace PTR gave about \textbf{107} expected
answers. We summed the optimal release probabilities of
\cref{thm:selective-frontier} at the observed reversal radii, allowing
certain release on all 18 datasets stable through radius five. Even this
upper bound gives \textbf{fewer than 123} expected answers, a gain of fewer
than 16 (\cref{app:small-variance}).

\section{Discussion}

Once an attainable summary profile is available, several decisions can use it. Changing a significance cutoff changes the region that
counts as a reversal. The summaries reachable at each radius stay the same.
The first intersection with the new region gives the reversal radius, and
a stored witness identifies the records that change the decision.

Even for a scalar sum on a finite integer domain, deciding whether at most
$k$ replacements can reach a specified target is weakly NP-complete. For continuous additions the regular support bound
$(\ell+1)^p$ is independent of batch size but grows with feature degree and
record dimension. For Pearson correlation on a rectangle with positive retained variances,
a batch using at most two distinct record values attains either endpoint.
A comparable bound for regression or covariance requires a separate proof.
The method applies to a rank statistic or graph count only if it admits a
fixed-dimensional additive representation. To claim an attained endpoint,
one also needs conditions such as continuity on a compact domain.

A noisy summary and a stability score allow different kinds of release.
Suppose a decision takes at least two labels and a release rule sees only
moments perturbed by Gaussian noise with positive definite covariance.
For every dataset, the noisy summary has a positive density throughout the
same Euclidean space. Thus any output event with probability zero on one dataset
also has probability zero on every other, even after randomized
postprocessing. For each label there is a dataset on which reporting it
would be wrong. A selectively correct rule must give that label probability
zero everywhere, so it always abstains. With the reversal radius as input,
\cref{thm:selective-frontier} permits release with probability $\delta$
even at radius one.

How much of the exact radius does private release need? For the UK Biobank
association, reversing the decision took 1,272 replacements. Certifying
stability through just nine already gave Laplace PTR more than a $99\%$
chance of reporting the call at $(\eps,\delta)=(2,10^{-6})$. In the
small-sample variance experiment, most calls lay one or two edits from
reversal. At $(\eps,\delta)=(2,10^{-4})$, Laplace PTR gave about 107 answers in expectation across 24,000 tests.
Even with exact radii, the expected total for any selectively correct rule
at that budget is below 123.

\appendix
\section{Full proof of weak NP-completeness}
\label{app:hardness}

Both parts of \cref{thm:hardness} reduce from \textsc{Subset Sum} with
positive integer weights. Padding first turns the original problem into
one with a prescribed subset size. For deletion, equality of two group
means enforces the target sum. For full replacement, a common offset
forces any successful edit to replace exactly the prescribed number of
records with zeros.

\subsection{Zero-correlation deletion}

Start from positive integers $a_1,\ldots,a_n$ and target
$0<T\le A=\sum_i a_i$.  Set
\begin{equation}
 B=A+T+1,\qquad q=n,\qquad L=2n,\qquad T'=nB+T,
 \label{eq:hardpadding}
\end{equation}
and define $L$ item weights
\begin{equation}
 c_i=B+a_i\quad(1\le i\le n),
 \qquad c_{n+i}=B\quad(1\le i\le n).
 \label{eq:harditems}
\end{equation}
Any $q$ items contribute $qB$ plus the sum of the selected
original $a_i$. Thus a size-$q$ subset sums to $T'$ exactly when those
original items sum to $T$. There are $n$ dummy items available to pad any
solution to size $q$. A subset of size $s<q$ sums to at most
$(n-1)B+A<T'$.

We now add anchors to keep both response groups nonempty and to force any
successful deletion to remove only item records. Let $C_{\rm tot}=\sum_{i=1}^L c_i$,
put $u=q+1$ and $P=q+1$, and choose an
integer $K$ large enough that
\begin{equation}
 x_0=K+\frac1P>
 \frac{C_{\rm tot}+(u-1)T'}{L-q}.
 \label{eq:xzerochoice}
\end{equation}
For example, take $K$ one greater than the floor of the right-hand side.
Choose the upper anchor
\begin{equation}
 M=\frac{(L-q+u)x_0-C_{\rm tot}+T'}{u}.
 \label{eq:Mchoice}
\end{equation}
The choice of $x_0$ gives the separation
\begin{equation}
 M-x_0=\frac{(L-q)x_0-C_{\rm tot}+T'}u>T'.
 \label{eq:anchorgap}
\end{equation}
Construct a rational dataset containing the $L$ item records $(c_i,1)$,
$u$ copies of the upper anchor $(M,1)$, and $u$ copies of the lower anchor
$(x_0,0)$.  Multiplying all first coordinates by the common positive
denominator $uP$ produces an integer dataset without changing whether its
correlation is zero.

Consider a deletion set of size at most $q$.  Suppose it deletes $s$ item
records with total weight $C_S$, $b$ upper anchors, and $a$ lower anchors.
Because each anchor type has $q+1$ copies, both response groups remain nonempty.
For binary $y$, zero covariance is equivalent to equality of the two group
means. The records with $y=0$ still have mean $x_0$, so the means agree exactly when
\begin{align}
 C_{\rm tot}-C_S+(u-b)M&=(L-s+u-b)x_0,\nonumber\\
 C_S&=T'+(s-q)x_0-b(M-x_0),
 \label{eq:hardidentity}
\end{align}
where the second line uses \eqref{eq:Mchoice}.

If $b\ge1$, the right-hand side of \eqref{eq:hardidentity} is at most
$T'-(M-x_0)<0$, whereas $C_S\ge0$. If $b=0$ and $s<q$, its only
noninteger term after expanding $x_0=K+1/P$ is $-(q-s)/P$, with
$1\le q-s<P$. Thus it cannot equal the integer $C_S$. A zero-correlation
witness must have $s=q$ and $b=0$. The budget then forces $a=0$, leaving
$C_S=T'$. By \eqref{eq:hardpadding}--\eqref{eq:harditems}, the selected
original weights solve \textsc{Subset Sum}. Conversely, a solution padded
with dummy items gives a size-$q$ deletion witness.

By \eqref{eq:anchorgap}, a surviving anchor of each type gives two
distinct first coordinates and two distinct responses, so both variances
are positive. The construction has polynomial bit length, and rational
arithmetic verifies a deletion witness in polynomial time. This proves
NP-completeness. The exact lattice algorithm of \cref{thm:lattice} is
pseudopolynomial for these integer moments, which establishes weak
NP-completeness.

\subsection{Full-replacement decision radius}

Use the positive exact-cardinality instance
$c_1,\ldots,c_L,T',q$ above.  Let $W=\sum_i c_i$, choose $H=W+1$, and set
\begin{equation}
 \X=\{0,H+c_1,\ldots,H+c_L\},\quad
D=(H+c_i)_{i=1}^L,\quad
 \theta=\sum_{x\in D}x-(qH+T').
 \label{eq:replacementhardconstruction}
\end{equation}
Define the binary decision
\begin{equation}
 f_\theta(D')=\one\!\left\{
   \left|\sum_{x\in D'}x-\theta\right|<\tfrac12\right\}.
 \label{eq:sumtargetoracle}
\end{equation}
All attainable sums are integers, so $f_\theta$ equals one exactly at sum
$\theta$, while $f_\theta(D)=0$.

Consider a replacement $D'$ at distance at most $q$.  Let $I$ be the changed
positions and let $h$ of the new records be zero.  The decrease in total sum
has the form
\begin{equation}
 hH+E,\qquad
 E=\sum_{i\in I}c_i-
   \sum_{\substack{i\in I:\text{new record }H+c_{j(i)}}}c_{j(i)}\le W.
 \label{eq:replacementdecrease}
\end{equation}
To reach $\theta$, the decrease must equal $qH+T'$. If $h<q$, this would
require $E=(q-h)H+T'>W$, contrary to \eqref{eq:replacementdecrease}.
Thus $h=q$. All $q$ replacements must introduce zero, and their original
$c_i$ must sum to $T'$. Conversely, any such selection reaches $\theta$
by replacing those $q$ records with zero.

Every constructed integer has polynomial bit length, and a proposed
replacement can be checked in polynomial time. A dynamic program over
positions, edit count, and attainable integer sums runs in pseudopolynomial
time. Thus deciding whether at most $q$ replacements change the label is
weakly NP-complete even for a scalar additive summary on a finite integer
domain.

\section{Empirical calculations and additional audits}
\label{app:empirical}

\subsection{Certifying the first reversal at \texttt{rs7903146}}
\label{app:biobank}

In genotype order CC, CT, TT, the counts are $(230399,184076,36801)$ for
participants with no diabetes and $(11942,12644,3173)$ for participants
with type 2 diabetes \citep[Table~2]{lehrer2021tcf}. These six cells exclude
the 1,024 participants with type 1 diabetes. Encode the three dosages $x$
by $-1,0,1$, and the two diagnoses $y$ by $-1,1$, in the orders just given.
For a histogram of cell proportions, let $\mu_x,\mu_y$ be the means,
$V_x,V_y$ the variances, and $C$ the covariance. For a mass change $v$ with
$\sum_i v_i=0$, the directional derivative of correlation is
$\sum_i v_i S_i/\sqrt{V_xV_y}$, where the score of cell $i=(x,y)$ is
\[
 S_i=(x-\mu_x)(y-\mu_y)
 -\frac C2\left(\frac{(x-\mu_x)^2}{V_x}+\frac{(y-\mu_y)^2}{V_y}\right).
\]
Let $H=1{,}272$ and $n=479{,}035$. On the convex hull of the histograms
reachable within $H$ replacements, the mean of each feature $g$ differs
from its observed mean by at most $H(\max g-\min g)/n$. Applying this
bound to $x,y,x^2,y^2,xy$ gives positive lower bounds for both variances.
Rational interval arithmetic puts the score for TT cases in $[2.39,2.70]$,
the score for CC cases in $[-1.33,-1.07]$, and the four remaining scores in
$[-0.24,0.81]$. Thus the same two cells have the highest and lowest scores
throughout the hull.

For $h\le H$, let $E_h$ be the histogram obtained by moving $h$ records
from TT cases to CC cases. The observed 3,173 TT cases suffice. Compare
any alternative histogram within $h$ replacements with $E_h$, padding the
alternative plan to $h$ steps by leaving records unchanged. Each step
from source $s$ to destination $t$ contributes
\[
 \frac{(S_s-S_{\rm TT\,case})+(S_{\rm CC\,case}-S_t)}
      {n\sqrt{V_xV_y}}\le 0
\]
to the derivative along the segment from the alternative to $E_h$.
The score order holds at every point on the segment, so $E_h$ minimizes
signed correlation. Each successive TT-to-CC move decreases correlation
by the same ordering. Since $r(E_H)>0$, all reachable correlations are
positive through $H$, and $E_h$ maximizes the two-sided $p$-value.

The test compares $t=r\sqrt{(n-2)/(1-r^2)}$ with a Student distribution
on $n-2$ degrees of freedom. At $E_{1271}$ and $E_{1272}$, respectively,
rational enclosures for the two-sided tail are $[4.69,4.88]\times10^{-8}$
and $[5.20,5.41]\times10^{-8}$. The first interval lies below
$5\times10^{-8}$ and the second above it. The
\href{\RepoURL/blob/main/experiments/uk_biobank_snp_radius.py}{certificate code}
evaluates the score intervals and bounds the tail integral by integration
by parts.

\subsection{The HapMap scan and edit witnesses}
\label{app:hapmap}

The PLINK tutorial pairs genotypes from 89 HapMap participants with a
simulated quantitative trait \citep{purcell2007plink,plinktutorial2026}.
Of 83,534 markers, 68,727 yielded defined two-sided Pearson tests.
The panel's Bonferroni cutoff is $0.05/68{,}727\simeq7.275\times10^{-7}$.

Only \texttt{rs2222162} passed the cutoff in the genome-wide scan
(\cref{fig:gwasmanhattan}, $r=0.571$, $p=5.27\times10^{-9}$).
The closest marker on the nonsignificant side was \texttt{rs219746}
($r=-0.490$, $p=1.10\times10^{-6}$).  For each of these markers we enumerated
all deletion subsets of up to five participants, subtracting each subset's
five moment sums from the cohort totals and comparing the retained $|r|$
with the critical value at the retained sample size
(\cref{eq:pcc-threshold}). This is the deletion case of \cref{thm:add-remove}.

At the conventional $5\times10^{-8}$ cutoff, \texttt{rs2222162} was again
the only hit. Its first reversal took two deletions. Three were needed to
make \texttt{rs219746} significant. At the panel cutoff used below, the
corresponding deletion radii were four and one. For \texttt{rs2222162},
even the smallest $|r|$ after three deletions was $0.520$, above the
critical value $0.505$. Four deletions could reduce $|r|$ to $0.502$,
below the new critical value $0.507$. Only seven of the
$\binom{89}{4}=2{,}441{,}626$ four-person subsets reversed the call. A
greedy deletion search found one of the seven. For \texttt{rs219746}, a
single deletion raised $|r|$ to $0.512$, above $0.499$. Among the other markers with a defined, nonsignificant baseline test, none
became significant after any single deletion for which the test remained defined.

For insertions and replacements we allowed dosages $\{0,1,2\}$ and trait
values in the public benchmark interval $[0,12]$, which contains every observed trait value.
For each dosage, we checked both trait endpoints, any covariance zero,
and any interior stationary point of correlation. At \texttt{rs2222162}
the largest $p$-value after one insertion was $5.78\times10^{-7}$,
below the panel cutoff. Adding two copies of $(0,12)$ raised it to
$6.26\times10^{-6}$. A single replacement with $(0,12)$ raised it to
$7.34\times10^{-7}$. The first reversal therefore took four deletions,
two insertions, or one replacement. At \texttt{rs219746}, one edit
sufficed in each model. Under replacement both markers have
$d_{\rm inst}=0$, so for either fixed marker Laplace PTR releases the
original call with probability $\delta$.

\paragraph{Private reports from individual participants.}
For each fixed marker, each participant reports a dosage in $\{0,1,2\}$
using three-category randomized response \citep{wang2017local}. The
participant also reports the trait after clipping it to $[0,12]$, adding
Laplace noise of scale $24/\eps$, and clipping again. Allocating $\eps/2$
to each report makes the pair pure $\eps$-locally private by composition.
The analyst applies the original public cutoff to the correlation of the
reported records and scores agreement with the unperturbed call.

At $\eps=8$, the local rule recovered the significant call in 87 of 20,000
runs ($0.435\%$, exact binomial $95\%$ interval $0.349$--$0.536\%$).
It called the nonsignificant marker positive in 20 of 20,000 runs
($0.100\%$). Across the two markers there were 87 true positives, 19,913 false negatives,
20 false positives, and 19,980 true negatives, giving $F_1=0.00865$. At $\eps=2$ the local rule called both
markers nonsignificant in every run. Central PTR with $\delta=10^{-4}$
releases the correct label with probability $0.010\%$ at either marker
and otherwise abstains. Each budget covers one fixed public marker. Releasing both markers for the
same participants requires accounting for both queries.

\subsection{Other measured associations}
\label{app:other-cohorts}

In the UCI hospital data we retained one encounter per patient
($n=71{,}518$) \citep{uci2014hospital}. At $\alpha=0.05$, the sorted boxes
certified that two associations remained significant through 128
replacements. One related length of stay to 30-day readmission. The other related the
number of laboratory procedures to the medication count. In 4,935 NHANES
adults, the unweighted association of BMI with mean systolic blood pressure
at $\alpha=0.05$ had a box score of eight and a PTR release probability of
$97.19\%$ at $(\eps,\delta)=(2,10^{-6})$ \citep{cdc2020nhanes}.

In a panel of 276 maize lines \citep{gapitmaize}, 2,953 of the 3,093
markers were polymorphic and gave defined dosage tests for measured
flowering time. Of these, 128 were significant at $0.05/3{,}093$, using
all markers for the Bonferroni denominator. At $(\eps,\delta)=(2,10^{-6})$,
the box-based rule had a mean release probability of $0.00263\%$ across
the 2,953 fixed-marker queries. These probabilities use the box certificate. A tighter lower bound on
stability could increase the release probability for the same marker.

\subsection{Variance tests under bounded replacement}
\label{app:small-variance}

Under participant replacement, Laplace PTR adds noise of scale $1/\eps$
to the stability score and releases the observed label if the noisy score
exceeds $\log(1/(2\delta))/\eps$. Randomized response flips the observed
label with probability $1/(1+e^\eps)$. A third rule adds Laplace noise of
scale $1/\eps$ to the $p$-value, whose global sensitivity is at most one,
and compares the result with the cutoff. Both direct rules satisfy pure
$\eps$-privacy and hence meet the same $(\eps,\delta)$ budget as PTR.

We simulated 2,000 Gaussian samples for each combination of three sample
sizes ($10,14,18$) and four standard deviations, giving 24,000 datasets.
For the variance test of $H_0\colon\sigma^2=0.12$, we clipped the
observations to $[-1,1]$ and computed $Q=\sum_i(x_i-\bar x)^2/0.12$.
With $G$ the $\chi^2_{n-1}$ distribution function, we used the two-sided
reference $p$-value $2\min\{G(Q),1-G(Q)\}$ and called $p\le\alpha$
significant. The chi-square reference is exact under independent Gaussian
sampling before clipping. We scored private decisions against the call on
each clipped sample. At $\alpha=0.05$, these samples gave 10,495
significant and 13,505 nonsignificant calls.

For each dataset we enumerated all subsets of up to five records, then
computed the range of variances after replacing each subset by the same
number of values in $[-1,1]$. If no reversal
occurred through five replacements, PTR used the capped score
$\min(d_{\rm inst},5)=5$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}l r r r r r r r@{}}
\toprule
 & \multicolumn{3}{c}{Originally significant} &
 \multicolumn{3}{c}{Originally nonsignificant} & \\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
Mechanism & TP & FN & Abstain & FP & TN & Abstain & $F_1$ \\
\midrule
DTI-based PTR       & 102 & 0 & 10,393 & 0 & 5 & 13,500 & 0.019 \\
\quad Answered tests only & 102 & 0 & --- & 0 & 5 & --- & 1.000 \\
Randomized response & 9,244 & 1,251 & 0 & 1,610 & 11,895 & 0 & 0.866 \\
Noisy $p$-value     & 5,665 & 4,830 & 0 & 3,562 & 9,943 & 0 & 0.575 \\
\bottomrule
\end{tabular}
\caption{Expected counts for 24,000 variance tests at $\alpha=0.05$ and
$(\eps,\delta)=(2,10^{-4})$, rounded to whole tests. A positive label
denotes a significant call. TP and TN agree with the unperturbed call.
FN and FP count only explicit reversals. In the full-sample $F_1$, an
abstention on a significant test also counts as a missed discovery. The
indented row excludes abstentions and scores only answered tests. All
scores use unrounded expected counts.
\href{\RepoURL/blob/main/experiments/results/ptr_discovery_outcomes.csv}{Counts and scores on the full parameter grid}.}
\label{tab:ptr-direct}
\end{table}

For discovery recall, an abstention on a significant test in
\cref{tab:ptr-direct} counts as a miss. If $A_+$ counts these abstentions,
then $F_1=2\,\mathrm{TP}/(2\,\mathrm{TP}+\mathrm{FP}+\mathrm{FN}+A_+)$.
In expectation, PTR reports about 102 of the 10,495 significant calls
(recall $0.97\%$) and about five nonsignificant calls. Conditional on an
answer its $F_1$ is one, but expected coverage is $0.446\%$. Randomized
response has $88.08\%$ recall and about 1,610 expected false positives.

Coverage and error among answered queries describe selective prediction
\citep{geifman2017selective}. To compare rules under a common loss, assign
unit loss to a wrong label, zero to a correct label, and $\lambda$ to an
abstention. At $\alpha=0.05$, $\delta=10^{-4}$, and $\eps=2$, PTR has
smaller expected loss on these datasets than randomized response when
$\lambda$ is below approximately $0.120$. At $\eps=8$, this crossover
falls to $0.00043$. Against the noisy $p$-value rule at $\eps=2$, PTR has lower expected loss
when $\lambda$ is below approximately $0.351$.

We evaluated six values of $\eps$ and three of $\delta$ at each cutoff
$\alpha\in\{0.01,0.05,0.10\}$. At $\eps=2$ and $\alpha=0.05$,
expected PTR coverage was $0.00545\%$, $0.446\%$, and $2.44\%$ for
$\delta=10^{-6},10^{-4},10^{-3}$, respectively. Increasing $\delta$ lowers
the release threshold. The two pure-DP rules use $\eps$ alone.

At $\alpha=0.05$, the counts $N_j$ of datasets with first reversal at
$j=1,\ldots,5$ were, in order, 12,525, 8,896, 1,802, 593, and 166.
No call changed in the other 18 datasets within five replacements. Bounding
their release probabilities by one gives the bound in \cref{sec:ptr-small-sample}.
At $(\eps,\delta)=(2,10^{-4})$,
\[
 \sum_{j=1}^{5}N_j\lambda_j+18\simeq122.951,
\]
using \eqref{eq:release-recurrence}. At the same $\eps$ and $\alpha$,
setting $\delta=1/n^2$ for each public cohort size gives pooled expected
PTR coverage of $6.59\%$. The
\href{\RepoURL/blob/main/experiments/results/ptr_small_sample_bound.json}{archived calculation}
reports both results for the same datasets.

\begingroup
\small
\setlength{\bibsep}{2pt}
\bibliographystyle{plainnat}
\bibliography{distance_to_instability}

\begin{thebibliography}{29}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Awan and Slavkovi{\'c}(2018)]{awanslavkovic2018ump}
Jordan Awan and Aleksandra Slavkovi{\'c}.
\newblock Differentially private uniformly most powerful tests for binomial
  data.
\newblock In \emph{Advances in Neural Information Processing Systems},
  volume~31, pages 4208--4218, 2018.
\newblock URL
  \url{https://proceedings.neurips.cc/paper/2018/hash/296472c9542ad4d4788d543508116cbc-Abstract.html}.

\bibitem[Basu et~al.(2006)Basu, Pollack, and Roy]{basupollackroy2006}
Saugata Basu, Richard Pollack, and Marie-Fran\c{c}oise Roy.
\newblock \emph{Algorithms in Real Algebraic Geometry}, volume~10 of
  \emph{Algorithms and Computation in Mathematics}.
\newblock Springer, Berlin, 2 edition, 2006.
\newblock \doi{10.1007/3-540-33099-2}.

\bibitem[Bringmann and Nakos(2021)]{bringmannnakos2021nfold}
Karl Bringmann and Vasileios Nakos.
\newblock Fast {$n$}-fold boolean convolution via additive combinatorics.
\newblock In \emph{48th International Colloquium on Automata, Languages, and
  Programming}, volume 198 of \emph{Leibniz International Proceedings in
  Informatics}, pages 41:1--41:17, 2021.
\newblock \doi{10.4230/LIPIcs.ICALP.2021.41}.

\bibitem[Broderick et~al.(2023)Broderick, Giordano, and
  Meager]{broderick2023automatic}
Tamara Broderick, Ryan Giordano, and Rachael Meager.
\newblock An automatic finite-sample robustness metric: When can dropping a
  little data make a big difference?, 2023.
\newblock arXiv preprint, version 5 (2023; first posted 2020), accessed 18
  November 2026.

\bibitem[{Centers for Disease Control and Prevention, National Center for
  Health Statistics}(2020)]{cdc2020nhanes}
{Centers for Disease Control and Prevention, National Center for Health
  Statistics}.
\newblock National health and nutrition examination survey, 2017--2018, 2020.
\newblock URL
  \url{https://wwwn.cdc.gov/nchs/nhanes/continuousnhanes/default.aspx?BeginYear=2017}.

\bibitem[Clore et~al.(2014)Clore, Cios, DeShazo, and Strack]{uci2014hospital}
John Clore, Krzysztof Cios, Jon DeShazo, and Beata Strack.
\newblock Diabetes 130-{US} hospitals for years 1999--2008, 2014.

\bibitem[Desfontaines et~al.(2022)Desfontaines, Voss, Gipson, and
  Mandayam]{desfontaines2022partition}
Damien Desfontaines, James Voss, Bryant Gipson, and Chinmoy Mandayam.
\newblock Differentially private partition selection.
\newblock \emph{Proceedings on Privacy Enhancing Technologies}, 2022\penalty0
  (1):\penalty0 339--352, 2022.
\newblock \doi{10.2478/popets-2022-0017}.

\bibitem[Dick et~al.(2023)Dick, Kulesza, Sun, and Suresh]{dick2023subset}
Travis Dick, Alex Kulesza, Ziteng Sun, and Ananda~Theertha Suresh.
\newblock Subset-based instance optimality in private estimation.
\newblock In \emph{Proceedings of the 40th International Conference on Machine
  Learning}, volume 202 of \emph{Proceedings of Machine Learning Research},
  pages 7992--8014, 2023.
\newblock URL \url{https://proceedings.mlr.press/v202/dick23a.html}.

\bibitem[Dwork and Lei(2009)]{dworklei2009}
Cynthia Dwork and Jing Lei.
\newblock Differential privacy and robust statistics.
\newblock In \emph{Proceedings of the 41st Annual ACM Symposium on Theory of
  Computing}, pages 371--380, 2009.
\newblock \doi{10.1145/1536414.1536466}.

\bibitem[Dwork and Roth(2014)]{dworkroth2014}
Cynthia Dwork and Aaron Roth.
\newblock The algorithmic foundations of differential privacy.
\newblock \emph{Foundations and Trends in Theoretical Computer Science},
  9\penalty0 (3--4):\penalty0 211--407, 2014.
\newblock \doi{10.1561/0400000042}.

\bibitem[Edelsbrunner et~al.(1986)Edelsbrunner, O'Rourke, and
  Seidel]{edelsbrunnerorourkeseidel1986}
Herbert Edelsbrunner, Joseph O'Rourke, and Raimund Seidel.
\newblock Constructing arrangements of lines and hyperplanes with applications.
\newblock \emph{SIAM Journal on Computing}, 15\penalty0 (2):\penalty0 341--363,
  1986.
\newblock \doi{10.1137/0215024}.

\bibitem[{GAPIT project}(2026)]{gapitmaize}
{GAPIT project}.
\newblock Maize diversity panel: numeric genotypes and measured traits.
\newblock Example data distributed with GAPIT, 2026.
\newblock URL
  \url{https://github.com/jiabowang/GAPIT/tree/ddf839ada45b668d821a8e324d477f7fc54a6e71/Documents}.
\newblock Files \texttt{mdp\_numeric.txt} and \texttt{mdp\_traits.txt},
  revision \texttt{ddf839a}.

\bibitem[Geifman and El-Yaniv(2017)]{geifman2017selective}
Yonatan Geifman and Ran El-Yaniv.
\newblock Selective classification for deep neural networks.
\newblock In \emph{Advances in Neural Information Processing Systems},
  volume~30, 2017.

\bibitem[Gu and Cai(2026)]{gucai2026saturated}
Jia Gu and T.~Tony Cai.
\newblock Learning sparse support under differential privacy: Adaptive
  algorithms and minimax limits, 2026.
\newblock arXiv preprint, accessed 18 November 2026.

\bibitem[Hampel et~al.(1986)Hampel, Ronchetti, Rousseeuw, and
  Stahel]{hampel1986robust}
Frank~R. Hampel, Elvezio~M. Ronchetti, Peter~J. Rousseeuw, and Werner~A.
  Stahel.
\newblock \emph{Robust Statistics: The Approach Based on Influence Functions}.
\newblock Wiley, New York, 1 edition, 1986.
\newblock ISBN 978-0-471-82921-8.
\newblock \doi{10.1002/9781118186435}.
\newblock URL
  \url{https://onlinelibrary.wiley.com/doi/book/10.1002/9781118186435}.

\bibitem[Harary(2024)]{harary2024efficient}
Marc Harary.
\newblock Efficient algorithms for the sensitivities of the pearson correlation
  coefficient and its statistical significance to online data.
\newblock \emph{arXiv preprint arXiv:2405.14686}, 2024.
\newblock \doi{10.48550/arXiv.2405.14686}.
\newblock arXiv preprint, accessed 18 November 2026.

\bibitem[Jannot et~al.(2015)Jannot, Ehret, and Perneger]{jannot2015threshold}
Anne-Sophie Jannot, Georg Ehret, and Thomas Perneger.
\newblock {$P < 5 \times 10^{-8}$} has emerged as a standard of statistical
  significance for genome-wide association studies.
\newblock \emph{Journal of Clinical Epidemiology}, 68\penalty0 (4):\penalty0
  460--465, 2015.
\newblock \doi{10.1016/j.jclinepi.2015.01.001}.

\bibitem[Ke and Avella~Medina(2026)]{keavellamedina2026threshold}
Tianjun Ke and Marco Avella~Medina.
\newblock The threshold breakdown point, 2026.
\newblock arXiv preprint, accessed 18 November 2026.

\bibitem[Kiefer and Wolfowitz(1960)]{kieferwolfowitz1960equivalence}
Jack Kiefer and Jacob Wolfowitz.
\newblock The equivalence of two extremum problems.
\newblock \emph{Canadian Journal of Mathematics}, 12:\penalty0 363--366, 1960.
\newblock \doi{10.4153/CJM-1960-030-4}.

\bibitem[Lehrer and Rheinstein(2021)]{lehrer2021tcf}
Steven Lehrer and Peter~H. Rheinstein.
\newblock Diabetes, cigarette smoking and transcription factor 7-like 2
  ({Tcf7L2}) in the {UK Biobank} cohort.
\newblock \emph{Bulletin de l'Acad\'emie Nationale de M\'edecine}, 205\penalty0
  (9):\penalty0 1146--1150, 2021.
\newblock \doi{10.1016/j.banm.2021.09.001}.

\bibitem[Moitra and Rohatgi(2023)]{moitrarohatgi2023auditing}
Ankur Moitra and Dhruv Rohatgi.
\newblock Provably auditing ordinary least squares in low dimensions.
\newblock In \emph{International Conference on Learning Representations}, 2023.

\bibitem[Nissim et~al.(2007)Nissim, Raskhodnikova, and Smith]{nissim2007smooth}
Kobbi Nissim, Sofya Raskhodnikova, and Adam Smith.
\newblock Smooth sensitivity and sampling in private data analysis.
\newblock In \emph{Proceedings of the 39th Annual ACM Symposium on Theory of
  Computing}, pages 75--84, 2007.
\newblock \doi{10.1145/1250790.1250803}.

\bibitem[{PLINK Project}(2009)]{plinktutorial2026}
{PLINK Project}.
\newblock {PLINK} 1.07 documentation and tutorial.
\newblock Official PLINK documentation, 2009.
\newblock URL
  \url{https://web.archive.org/web/20250805140709id_/https://zzz.bwh.harvard.edu/plink/dist/plink-doc-1.07.pdf}.
\newblock Archived official documentation, accessed 19 November 2026; frozen
  tutorial archive SHA-256
  ece80a18bb9418318dc41e6e2afbf80fc386bbb51809c75f35f1238385b84c70.

\bibitem[Purcell et~al.(2007)Purcell, Neale, Todd-Brown, Thomas, Ferreira,
  Bender, Maller, Sklar, de~Bakker, Daly, and Sham]{purcell2007plink}
Shaun Purcell, Benjamin Neale, Kathe Todd-Brown, Lori Thomas, Manuel A.~R.
  Ferreira, David Bender, Julian Maller, Pamela Sklar, Paul I.~W. de~Bakker,
  Mark~J. Daly, and Pak~C. Sham.
\newblock {PLINK}: A tool set for whole-genome association and population-based
  linkage analyses.
\newblock \emph{American Journal of Human Genetics}, 81\penalty0 (3):\penalty0
  559--575, 2007.
\newblock \doi{10.1086/519795}.

\bibitem[Shen et~al.(2026)Shen, Tong, and Wang]{shen2026efficientptr}
Tao Shen, Xin~T. Tong, and Wanjie Wang.
\newblock A general framework for optimal differentially private estimation.
\newblock \emph{arXiv preprint arXiv:2605.03264}, 2026.
\newblock \doi{10.48550/arXiv.2605.03264}.
\newblock arXiv preprint, version 3, accessed 12 December 2026.

\bibitem[Tchakaloff(1957)]{tchakaloff1957formules}
Vassil Tchakaloff.
\newblock Formules de cubatures m{\'e}caniques {\`a} coefficients non
  n{\'e}gatifs.
\newblock \emph{Bulletin des Sciences Math{\'e}matiques}, 81\penalty0
  (3):\penalty0 123--134, 1957.
\newblock URL
  \url{https://mmib.math.bas.bg/wp-content/uploads/11130-B-Vl_CHAKALOV.pdf}.
\newblock Institutional collected-works bibliographic locator; original article
  has no DOI located.

\bibitem[Wang et~al.(2017)Wang, Blocki, Li, and Jha]{wang2017local}
Tianhao Wang, Jeremiah Blocki, Ninghui Li, and Somesh Jha.
\newblock Locally differentially private protocols for frequency estimation.
\newblock In \emph{26th USENIX Security Symposium}, pages 729--745, 2017.
\newblock URL
  \url{https://www.usenix.org/conference/usenixsecurity17/technical-sessions/presentation/wang-tianhao}.

\bibitem[Winkler(1988)]{winkler1988extreme}
Gerhard Winkler.
\newblock Extreme points of moment sets.
\newblock \emph{Mathematics of Operations Research}, 13\penalty0 (4):\penalty0
  581--587, 1988.
\newblock \doi{10.1287/moor.13.4.581}.

\bibitem[Zuo(2001)]{zuo2001breakdown}
Yijun Zuo.
\newblock Some quantitative relationships between two types of finite sample
  breakdown point.
\newblock \emph{Statistics \& Probability Letters}, 51\penalty0 (4):\penalty0
  369--375, 2001.
\newblock \doi{10.1016/S0167-7152(00)00177-2}.

\end{thebibliography}
\endgroup

\end{document}